\documentclass[11pt,a4paper]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[hidelinks,pdfauthor={Sai Vemprala},pdftitle={Spacetime cannot be continued back through a conformally regular power-law Big Bang: past C0-inextendibility without symmetry}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Mt}{\widetilde{M}}
\newcommand{\gt}{\tilde{g}}
\newcommand{\gh}{\hat{g}}
\newcommand{\kt}{\tilde{k}}
\newcommand{\Be}{\mathrm{B}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\BB}{\mathbb{B}}
\newcommand{\Riem}{\mathbf{R}}
\title{Spacetime cannot be continued back through\\ a conformally regular power-law Big Bang:\\ past $C^0$-inextendibility without symmetry}
\author{Sai Vemprala}
\date{31 December 2026 (version 2)}

\begin{document}
\maketitle

\begin{abstract}
We prove that a class of inhomogeneous big-bang spacetimes cannot be continued to the past, even with a merely continuous metric. Let $n\ge2$, let $N$ be a connected $n$-manifold, and let $g=\Omega^2(-\dd\tau^2+h_\tau)$ on $(0,\tau_1)\times N$, where the Riemannian metrics $h_\tau$ are $C^2$ up to $\tau=0$, with $h_0$ complete and, on each interval $[0,\tau_2]$ with $\tau_2<\tau_1$, $h_\tau\ge\lambda^2h_0$ for some $\lambda>0$, and where $\Omega/\tau^m\to\beta(x)>0$ locally uniformly as $\tau\to0$, for some $m>0$. No symmetry is assumed: $h_\tau$ may be curved and change in time, and $\beta$ may vary in space. Then the spacetime is past $C^0$-inextendible: no extension with a continuous Lorentzian metric has a boundary point that is the past end point of a timelike curve coming out of the spacetime; nothing else is assumed of the extension. This contains the FLRW models with $a(t)\sim t^p$, $0<p<1$, of an earlier paper and covers warped products over complete Riemannian manifolds, spatially homogeneous models with a regular conformal metric, a neighbourhood of a compact singularity surface in any spacetime of the form $Z^{2r}G$ with $G$ smooth (the form of isotropic singularities in the gauge of Anguige and Tod), and a family of inhomogeneous dust solutions. The proof compares the volume of small chronological diamonds with a power of their time separation. The main new step, to our knowledge, is an estimate in the rest frame of the two tips of a diamond: the regular metric differs there from the flat one by $O(H^2)$, $H$ the time extent, uniformly in the boost. The theorem fails for $n=1$ or $m=0$. The proofs were produced and checked by AI systems; no human has read them (Section~\ref{sec:method}). The main theorem and the warped-product case are now machine-checked in Lean~4 by a different proof (Section~\ref{sec:lean}). In plain terms: for these model universes, which need not be uniform, the big bang is an edge of spacetime that no observer's path can be continued back through.
\end{abstract}

\section{Introduction}

\subsection{The question and the result}

The FLRW models of cosmology with a decelerating power-law big bang, $g=-\dd t^2+a(t)^2h_K$ with $a(t)\sim t^p$ and $0<p<1$, become singular as $t\to0$: the curvature blows up, so the metric has no $C^2$ extension. In \cite{P1} it was shown that they have no extension to the past even with a continuous metric, in the sense of Definition~\ref{def:past} below. Those models are exactly homogeneous and isotropic. This paper removes the symmetry. The models keep one feature of the FLRW big bang: after division by a power of a time function, the metric is regular up to the singularity. In particular all spatial directions shrink at the same rate; the definition below asks for more than that.

\begin{definition}\label{def:class}
Let $n\ge1$ be an integer. A \emph{conformally regular power-law big bang} consists of a connected smooth $n$-manifold $N$, a number $\tau_1\in(0,\infty]$, a family $(h_\tau)_{0\le\tau<\tau_1}$ of Riemannian metrics on $N$ and a function $\Omega:(0,\tau_1)\times N\to(0,\infty)$ such that
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item in local coordinates of $N$ the components of $h_\tau$ are $C^2$ functions of $(\tau,x)$ on $[0,\tau_1)\times N$, with one-sided derivatives at $\tau=0$;
\item the Riemannian distance $d_0$ of $h_0$ makes $N$ a complete metric space (we say that $h_0$ is complete), and for every $\tau_2\in(0,\tau_1)$ there is $\lambda>0$ with $h_\tau\ge\lambda^2h_0$ for all $\tau\in[0,\tau_2]$;
\item $\Omega$ is of class $C^2$, and there are a number $m>0$ and a continuous function $\beta:N\to(0,\infty)$ such that $\Omega(\tau,x)/\tau^m\to\beta(x)$ as $\tau\to0$, uniformly for $x$ in compact subsets of $N$.
\end{enumerate}
Its \emph{spacetime} is
\[
M=(0,\tau_1)\times N,\qquad g=\Omega^2\bigl(-\dd\tau^2+h_\tau\bigr),
\]
time-oriented by $\partial_\tau$. The number $m$ is its \emph{exponent}.
\end{definition}

Here $h_\tau\ge\lambda^2h_0$ means $h_\tau(X,X)\ge\lambda^2h_0(X,X)$ for all tangent vectors $X$. If $N$ is compact, (ii) follows from (i): $h_0$ is complete, and the positive continuous function $(\tau,X)\mapsto h_\tau(X,X)$ has a positive minimum on the compact set of all $(\tau,X)$ with $0\le\tau\le\tau_2$ and $h_0(X,X)=1$. Condition (ii) is there to keep timelike curves from running off to spatial infinity in finite time when $N$ is not compact. Nothing is assumed about the curvature of $h_\tau$, about its dependence on $\tau$ beyond (i) and (ii), about the derivatives of $\Omega$ near $\tau=0$, or about field equations. The FLRW models above are the case $h_\tau=h_K$, $\Omega=a$, with $\tau$ the conformal time and $m=p/(1-p)$ (Corollary~\ref{cor:warped}).

\begin{definition}\label{def:ext}
A \emph{$C^0$-extension} of a spacetime $(M,g)$ is a smooth isometric embedding $\iota:M\to\Mt$ into a Lorentzian manifold $(\Mt,\gt)$ of the same dimension, where $\Mt$ is a smooth manifold, $\gt$ is a continuous Lorentzian metric on $\Mt$, and the topological boundary $\partial\iota(M)$ of $\iota(M)$ in $\Mt$ is not empty.
\end{definition}

Manifolds are Hausdorff. Nothing else is assumed about $(\Mt,\gt)$: no connectedness, no second countability, no time orientation, no causality condition.

\begin{definition}\label{def:past}
Let $\iota:M\to\Mt$ be a $C^0$-extension of a time-oriented spacetime. The \emph{past boundary} $\partial^-\iota(M)$ is the set of points $\tilde p\in\partial\iota(M)$ for which there is a smooth curve $\tilde\gamma:[0,1]\to\Mt$, timelike at every parameter value including $0$, with $\tilde\gamma(0)=\tilde p$, $\tilde\gamma((0,1])\subset\iota(M)$ and $\iota^{-1}\circ\tilde\gamma|_{(0,1]}$ future directed. The spacetime $(M,g)$ is \emph{past $C^0$-inextendible} if no $C^0$-extension has $\partial^-\iota(M)\neq\emptyset$.
\end{definition}

These are Definitions~1.1 and~1.2 of \cite{P1}, which follow Sbierski \cite[Definitions~1.2--1.4]{S23}.

\begin{theorem}\label{thm:main}
Let $n\ge2$. The spacetime of every conformally regular power-law big bang of dimension $n+1$ is past $C^0$-inextendible.
\end{theorem}

\begin{remark}\label{rem:c1}
The proof uses the embedding $\iota$ only as a $C^1$ map with $\iota^*\gt=g$, and the curve $\tilde\gamma$ only as a $C^1$ curve. So Theorem~\ref{thm:main} holds, with the same proof, when the embedding $\iota$ of Definition~\ref{def:ext} and the curve $\tilde\gamma$ of Definition~\ref{def:past} are only required to be of class $C^1$; the manifold $\Mt$ remains smooth. We use this in Corollary~\ref{cor:warped}, where the natural time coordinate differs from $\tau$ by a diffeomorphism that is only $C^3$. The formal verification of Section~\ref{sec:lean} concerns smooth $\iota$ and $\tilde\gamma$ only, and its proof of Corollary~\ref{cor:warped} does not go through this remark.
\end{remark}

The conclusion is about the past boundary only, and only about the boundary points that are reached by a timelike curve. It says nothing about the future of these spacetimes, which is not restricted by Definition~\ref{def:class}. The two restrictions $n\ge2$ and $m>0$ cannot be dropped: for $m=0$ and $\Omega=1$ the metric is regular at $\tau=0$ and extends, and for $n=1$ the spacetime $\tau^{2m}(-\dd\tau^2+\dd x^2)$ has a $C^0$-extension through $\tau=0$ with a non-empty past boundary (Section~\ref{sec:limits}).

\subsection{Four applications}

Throughout, $n\ge2$.

\begin{corollary}[Warped products]\label{cor:warped}
Let $(N,h)$ be a connected complete Riemannian $n$-manifold with $h$ of class $C^2$, let $t_1\in(0,\infty]$, and let $a:(0,t_1)\to(0,\infty)$ be a $C^2$ function such that $a(t)/t^p\to a_0\in(0,\infty)$ as $t\to0^+$ for some $0<p<1$. Then the spacetime $\bigl((0,t_1)\times N,\ -\dd t^2+a(t)^2h\bigr)$, time-oriented by $\partial_t$, is past $C^0$-inextendible.
\end{corollary}

For extensions with a locally Lipschitz metric, past inextendibility of the warped products $-\dd t^2+a(t)^2h$ over complete Riemannian manifolds, with a smooth scale factor that tends to $0$ and has a particle horizon, is a theorem of Sbierski \cite[Theorem~3.7]{S20}. Corollary~\ref{cor:warped} is the corresponding statement for merely continuous extensions, under the stronger assumption that the scale factor is asymptotic to a power. For $N$ a simply connected space form and $t_1=\infty$ it is \cite[Theorem~1.3]{P1}; the proof given here does not use \cite{P1}, so it is also a second proof of that theorem. Compared with \cite{P1}, Corollary~\ref{cor:warped} allows a finite $t_1$, quotients of the space forms, and every other complete $(N,h)$.

\begin{corollary}[Homogeneous slices]\label{cor:homog}
Let $N$, $\tau_1$, $(h_\tau)$ and $\Omega$ satisfy \textup{(i)} and \textup{(iii)} of Definition~\ref{def:class}, and suppose that a group acts on $N$ transitively by diffeomorphisms that are isometries of every $h_\tau$. Then \textup{(ii)} holds as well, and the spacetime $\bigl((0,\tau_1)\times N,\ \Omega^2(-\dd\tau^2+h_\tau)\bigr)$ is past $C^0$-inextendible.
\end{corollary}

This covers the spatially homogeneous models, of Bianchi or Kantowski--Sachs type, whose conformal metric $-\dd\tau^2+h_\tau$ is regular at the big bang, on their whole time interval; the spatial metric may change its shape in time. The FLRW models over the simply connected space forms are among the cases in which $h_\tau$ does not depend on $\tau$.

\begin{corollary}[Conformal gauge with a compact slice]\label{cor:gauge}
Let $(\mathcal M,G)$ be a smooth Lorentzian manifold of dimension $n+1$, let $Z:\mathcal M\to\R$ be a smooth function whose zero set $N=Z^{-1}(0)$ is compact and connected, with $\dd Z$ timelike at every point of $N$, and let $r>0$. Then $N$ has an open neighbourhood $\mathcal U$ in $\mathcal M$ such that the spacetime
\[
\bigl(\mathcal U\cap\{Z>0\},\ Z^{2r}G\bigr),
\]
time-oriented so that $Z$ increases to the future, is isometric to the spacetime of a conformally regular power-law big bang with exponent $r$. In particular it is past $C^0$-inextendible.
\end{corollary}

Metrics of the form $Z^{2r}G$, with $G$ regular across the hypersurface $Z=0$, arise in the study of \emph{isotropic singularities}. The notion is due to Goode and Wainwright \cite{GW85}. As described in \cite[Section~1]{AT1} and \cite[Definition~2.1]{ES}, the physical metric is a conformal factor that vanishes on the singularity, times a metric that is regular there. Such singularities are studied in connection with Penrose's Weyl curvature hypothesis \cite{Pen}, which asks the Weyl curvature to be small at the initial singularity; see the introduction of \cite{AT1} and \cite{Tod03,Tod23}. The definition of \cite{ES} allows conformal factors that are not a power of a smooth function, for instance $T\log(1/T)$ in terms of a smooth time function $T$; such factors are not covered here. The form $Z^{2r}G$ is the one that isotropic singularities take in the gauge of Anguige and Tod, and so it describes a subclass. For a perfect fluid with pressure $(\gamma-1)\rho$, they write the physical metric as $\Omega^2$ times a regular metric and take $Z=\Omega^{(3\gamma-2)/2}$ as the smooth function that vanishes on the singularity surface \cite[Section~4.1, equation~(20) of the arXiv version]{AT1}. In the notation used here this is $r=2/(3\gamma-2)$, so $r=1$ for radiation and $r=2$ for dust. According to the abstract of \cite{AT1}, for $1<\gamma\le2$ the Cauchy problem for the conformal Einstein equations with data on the singularity surface is well posed, the data being the $3$-metric of the surface. Corollary~\ref{cor:gauge} applies to a solution of this kind whenever its regular metric $G$ and the function $Z$ are smooth on a neighbourhood of a compact singularity surface; if they are given only on one side of the surface, see Remark~\ref{rem:boundary}. A list of solutions from the literature to which the corollaries apply, according to the sources, is given in Section~\ref{sec:sources}.

\begin{corollary}[An inhomogeneous dust solution]\label{cor:szekeres}
Let $a,b,c,k:\R\to\R$ be smooth functions with $k\ge0$ such that
\[
A(x,y,z)=a(z)x+b(z)y+c(z)+\tfrac59k(z)(x^2+y^2)
\]
is bounded below on $\R^3$ by a positive constant; for example $a=b=0$, $c=1$, $k=2+\sin z$. Then the spacetime
\[
M=(0,\infty)\times\R^3,\qquad g=-\dd t^2+t^{4/3}\Bigl(\dd x^2+\dd y^2+\bigl(A+k\,t^{2/3}\bigr)^2\dd z^2\Bigr),
\]
time-oriented by $\partial_t$, is past $C^0$-inextendible.
\end{corollary}

These metrics belong to the class of dust solutions of the Einstein equations found by Szekeres \cite{Sz}. The family without decaying mode, with the coefficient $5k/9$, and the time substitution and conformal form used in the proof below are in the survey of Scott and Ericksson \cite[equations~(11)--(17)]{SE}. What is added here is the lower bound on $A$, which makes \textup{(ii)} and the completeness of $h_0$ hold on all of $\R^3$. Friedmann-like singularities of Szekeres models were studied by Goode and Wainwright \cite{GW82}; see also \cite{GCW}. If $k\equiv0$ the assumption forces $a=b=0$, and the metric is the flat dust FLRW metric, which is covered by \cite{P1}. The matter is dust with four-velocity $\partial_t$ and density $\rho=4A/\bigl(3t^2(A+kt^{2/3})\bigr)$, in units with $8\pi G_{\rm Newton}=1$; the density is not constant on the slices unless $k/A$ is. The script \texttt{anc/check\_szekeres.py} confirms the field equations numerically at random points; Corollary~\ref{cor:szekeres} itself does not depend on them.

\subsection{The idea of the proof}

The proof follows the strategy of \cite{P1}, with a different way of doing the estimates in the model. Suppose a past boundary point $\tilde p$ exists. The curve $\tilde\gamma$ that reaches it converges, in the coordinates $(\tau,x)$, to a point $(0,y)$ of the big bang (Section~\ref{sec:end}). In a chart of the extension around $\tilde p$ the metric is close to the Minkowski metric. For two points $A\ll q$ of $M$ near $\tilde p$ let $T(A,q)$ be their time separation and $V(A,q)$ the volume of the chronological diamond between them, both computed in $M$. The chart forces
\begin{equation}\label{eq:introflat}
\frac{V(A,q)}{c_n\,T(A,q)^{n+1}}\longrightarrow1
\end{equation}
as the points approach $\tilde p$, as long as $T(A,q)$ stays comparable to the chart size of the diamond (Section~\ref{sec:chart}); here $c_n$ is the Minkowski constant. This step needs no causality assumption on the extension, because the diamonds of $M$ and of the chart are shown to be the same sets.

In the model, the regular metric $\gh=-\dd\tau^2+h_\tau$ is extended a little across $\tau=0$ (this auxiliary extension has nothing to do with the extension $\Mt$), and the pair $(A,q)$ is described in normal coordinates of $\gh$ at $A$, boosted to the rest frame of the two points and scaled so that $A=0$ and $q=(1,0)$. The boost can be arbitrarily large, because nothing prevents the curve $\tilde\gamma$ from being almost lightlike in the coordinates $(\tau,x)$. The key estimate (Proposition~\ref{prop:rest}) says that in these coordinates $\gh$ differs from the Minkowski metric by $O(H^2)$, where $H=\tau(q)-\tau(A)$ up to higher order, \emph{with a constant that does not depend on the boost}. The reason is that the error is governed by the curvature tensor, which is a quadratic form on two-vectors, and a boost of Lorentz factor $\gamma$ stretches two-vectors by at most $2\gamma$, while the scale of the chart is $H/\gamma$. In the same coordinates the conformal factor is, up to a constant and a small error, $(t+vX_1)^m$, where $v$ is the velocity of the boost. This reduces the problem to the flat model $(t+vX_1)^{2m}\eta$ on the unit diamond, uniformly in $v$. There one finds (Section~\ref{sec:model}) an upper bound for the time separation that holds for every $v$, and a lower bound for the volume that holds for $v\ge w$, for any fixed $w<1$. Together they give
\begin{equation}\label{eq:intromodel}
\liminf\ \frac{V(A,q)}{c_n\,T(A,q)^{n+1}}\ \ge\ w^{m(n+1)}\,\ell,\qquad \ell=\frac{b^\nu\,\Be(b\nu,\nu)}{\Be(\nu,\nu)},\quad b=2m+1,\quad \nu=\frac{n+1}{2},
\end{equation}
and $\ell>1$ exactly when $n\ge2$ and $m>0$. The number $\ell$ is the null limit of the volume ratio found in \cite{P1} and, for $n=3$, in \cite{G}.

To use \eqref{eq:intromodel} one needs a pair whose relative velocity is at least $w$ and whose time separation is comparable to its chart size. The curve $\tilde\gamma$ need not provide one. As in \cite{P1} we therefore take a second upper end point: starting from a pair $(A,Q)$ on the curve, we choose $q$ inside the diamond of $(A,Q)$, at fixed coordinates in the rest frame of $(A,Q)$. By the addition of velocities the pair $(A,q)$ has relative velocity at least $w$ whatever the velocity of $(A,Q)$ is, and its time separation is a fixed fraction of that of $(A,Q)$. Choosing $w$ with $w^{m(n+1)}\ell=\sqrt\ell$ puts \eqref{eq:introflat} and \eqref{eq:intromodel} in contradiction (Section~\ref{sec:proof}).

\subsection{Earlier work}\label{sec:earlier}

The study of continuous extensions started with Sbierski's proof that the Schwarzschild spacetime is $C^0$-inextendible \cite{S18}. For cosmological models, Galloway and Ling \cite{GL} considered flat and hyperbolic FLRW models with sublinear, increasing scale factor and showed among other things that all two-dimensional such models are $C^0$-extendible through the big bang \cite[Section~3.2]{GL} and that the Milne-like models with $K=-1$, which have no particle horizon, are $C^0$-extendible \cite[Theorem~3.4]{GL}. Galloway, Ling and Sbierski \cite{GLS} proved that future timelike geodesic completeness of a globally hyperbolic spacetime excludes a future boundary, and Sbierski \cite{S23} and Ling \cite{Li} proved inextendibility results for FLRW models without particle horizons. For models with particle horizons, \cite[Section~1.2]{S23} records the locally Lipschitz result below as the only one available, and the introduction of \cite{GvB} describes the question for continuous extensions as very open. The results closest to Theorem~\ref{thm:main} that we know are the following.
\begin{itemize}[leftmargin=2em,label=$\bullet$]
\item Sbierski \cite[Theorem~3.7]{S20} proved past inextendibility with a locally Lipschitz metric for the warped products $-\dd t^2+a(t)^2\bar g$ over complete Riemannian manifolds with smooth $a$, $a\to0$ and a particle horizon; it is stated for three-dimensional slices, with a footnote saying that the argument is unchanged in other dimensions. This is the class of Corollary~\ref{cor:warped} with a more general scale factor.
\item Galloway and Ling \cite[Corollary~4.2]{GL} excluded strongly spherically symmetric $C^0$-extensions of flat models with $a'(0)\in(0,\infty]$, and Graf and van den Beld-Serrano \cite{GvB} excluded, in four dimensions, a class of axisymmetric extensions compatible with the coordinates of \cite{GL}.
\item Le \cite{Le1,Le2} introduced the comparison of the volume of small diamonds with a power of the distance between their tips as an extendibility test. For merely continuous extensions his criterion requires the extension to be strongly causal and locally null-non-accumulating \cite{Le1}.
\item Gunara \cite[Proposition~5.1]{G} removed every causality condition on the extension for the metrics $\eta^{2q}b(\eta,x)(-\dd\eta^2+k_{\rm flat})$ on $(0,E)\times\Gamma\backslash\R^3$ with $|q-1/2|<\varepsilon_*$, where $\varepsilon_*<1/4$ is not made explicit and $b$ is a positive factor that may vary in space. In the notation used here $q=m$ and $n=3$, the spatial metric is flat and does not depend on time, and the exponent is restricted to a neighbourhood of $m=1/2$. The geometric part of that proof (the curve placed on the time axis of a chart, convergence of the conformal time to $0$ by the Hausdorff property, a homotopy of timelike curves in place of a causality condition) is the same strategy as in \cite{P1} and in Sections~\ref{sec:end} to~\ref{sec:chart} below.
\item The earlier paper \cite{P1} proved Theorem~\ref{thm:main} for the FLRW models over the simply connected space forms, on $(0,\infty)$: $h_\tau$ independent of $\tau$, $\Omega$ a function of $\tau$ alone, every $m>0$ and every $n\ge2$. The chart lemmas of Section~\ref{sec:chart}, the null-limit constant $\ell$ with its strict inequality (Lemma~\ref{lem:ell}) and the idea of a second upper end point are taken from there, and the bounds $1/(m+1)$ and $1/\sqrt b$ of Proposition~\ref{prop:time} and the integral of Lemma~\ref{lem:integral} have their counterparts in \cite[Lemmas~5.1--5.3]{P1}. The model estimates of \cite{P1} use explicit conformally flat coordinates and an affine interpolation of curves, and they first exclude that the curve becomes lightlike in the conformal picture. None of this is available when the slices are curved and change in time.
\item The preprint \cite{BKL}, declared there to be primarily AI-generated, constructs vacuum spacetimes with prescribed oscillatory singularities and proves that none of its past inextendible causal curves has an accumulation point in an extension with a continuous metric \cite[Theorem~10.3]{BKL}. That proof compares time separations only. It deforms a causal curve by replacing longer and longer initial pieces by geodesics, which is the homotopy of Lemma~\ref{lem:homotopy} below, and it treats pairs of points that become null related by a transverse second variation with Jacobi fields. It needs smooth convergence of rescaled metrics to a Kasner metric with distinct exponents, and its contradiction comes from the Weyl curvature of that limit. In the class considered here the rescaled limits are conformally flat, and Definition~\ref{def:class} gives no control of any derivative of $\Omega$ near $\tau=0$; so that argument does not apply as written, and the volume of the diamond is used instead. When $\Omega$ is smooth, as in Corollaries~\ref{cor:gauge} and~\ref{cor:szekeres}, an adaptation of the argument of \cite{BKL} that uses the Ricci curvature of the rescaled limit in place of its Weyl curvature may be possible; we have not examined this.
\item The preprint \cite{KL}, which declares that it has no human author, proves inextendibility results for continuous extensions, with no causality hypothesis, for inhomogeneous Kasner-like singularities one of whose spatial exponents is negative. In the spacetimes considered here all directions contract, and they are outside its hypotheses.
\item A pull request merged into a public GitHub repository of Lean formalisations on 26 December 2026 \cite{TM} records, according to its description, which we have not checked, a statement without symmetry in four dimensions, for spacetimes with a contracting collar $-N^2\dd\tau^2+h_{ij}\dd x^i\dd x^j$ that satisfies integrability conditions expressing a particle horizon, and for extensions whose metric is continuous \emph{and has locally integrable weak first derivatives}: a local statement about the set through which curves can leave the collar and, in its global form, for flat and hyperbolic decelerating FLRW models and inhomogeneous perturbations of them, an empty past boundary. This is the closest earlier claim in the inhomogeneous direction that we know. Its description states that the case of merely continuous extensions remains open. Theorem~\ref{thm:main} needs no weak derivatives of the extension and holds in every dimension $n\ge2$; on the other hand the collars of \cite{TM} are not required to have a regular conformal metric.
\end{itemize}

What is new here, to our knowledge, is the conclusion for merely continuous extensions, with no condition on the extension, for metrics whose regular part has arbitrary curvature and depends on time, in every dimension $n\ge2$ and for every exponent $m>0$; the boost-uniform estimate of Proposition~\ref{prop:rest} that makes this possible, in the form needed here; and the one-step form of the second end point argument, which needs no bound on how fast the curve approaches the light cone. The ingredients of that estimate are classical. That the components of a curvature tensor grow at most like $\gamma^2$ under a boost is the statement that curvature has boost weight at most two (see for instance \cite[Section~2]{OPP}); we give the short proof (Lemma~\ref{lem:boost}). Control of the exponential map through Jacobi fields, under curvature bounds relative to an observer, is used in \cite{CL}, and expansions of the volume of small causal diamonds are in \cite{GS}. Homotopies of timelike curves in place of a causality condition appear in \cite{GL,S18,S23}, besides \cite{G,P1,BKL}. What we have not found in the literature is the combination: an estimate for the rescaled exponential chart that is uniform in the boost, for a regular metric that is neither flat nor independent of time. The search of the literature (arXiv, Hexagon, Zenodo and GitHub, up to 31 December 2026 UTC) was done by AI systems and cannot be exhaustive.

\subsection{How this paper was produced}\label{sec:method}

This paper is primarily AI-generated. The proof of Theorem~\ref{thm:main} was found and first written by a multi-agent run of the AI system GPT-6.3 Astra (at its ``Ultra'' setting), which also ran two rounds of its own AI referees on it, each with separate readers for the line-by-line derivation, the hypotheses, hidden assumptions on the extension, the conclusion, the numbers and the prior work. The same run proposed the statements of Corollaries~\ref{cor:gauge} and~\ref{cor:szekeres} and the homogeneous case, compiled the list of solutions in Section~\ref{sec:sources} from the cited sources, and had that list read by two further rounds of its referees. The AI system Claude (Fable~5.2) then read the proof line by line and re-derived each step, tested the key estimate of Proposition~\ref{prop:rest} numerically on a curved, time-dependent example with Lorentz factors up to $10^4$, checked the constants, verified the field equations of Corollary~\ref{cor:szekeres} numerically, wrote the proofs of the four corollaries as given here, and wrote the text of this paper. Two changes with respect to the statement refereed in the first run are Claude's: in condition (ii) of Definition~\ref{def:class} the constant $\lambda$ may depend on an upper bound for the time, which is all the proof uses, and Corollary~\ref{cor:homog} is stated for the whole time interval. After the text was written, two further Claude agents refereed it. One read Sections~\ref{sec:flat} to~\ref{sec:proof} line by line, re-derived each step, ran its own numerical tests of Proposition~\ref{prop:rest} and of the constants, and reported no error and nine points of wording and bookkeeping. The other read Section~1 and Section~\ref{sec:limits}, the two changes just mentioned and the statements about earlier work; it compared the latter with the notes of the first run, re-derived the four corollaries, and checked the field equations of Corollary~\ref{cor:szekeres} with its own code. It reported no error in a stated result, five minor points in the mathematical text, and a number of places where the abstract and Section~\ref{sec:earlier} overstated a claim or lacked an attribution. The points of both reports have been addressed in this version, except for two suggested additions to Section~\ref{sec:limits} (a further example and further references) that we could not verify; the passages rewritten in response have not been refereed again. The author directed the work. No human expert has read the proofs. When the first version of this paper was posted, nothing in it had been formalised in a proof assistant; Theorem~\ref{thm:main} and Corollary~\ref{cor:warped} have been formalised since (Section~\ref{sec:lean}). This second version differs from the first by that section, by the sentences that refer to it, by the reference \cite{P3} and by the Lean files; the statements and the proofs are unchanged. The programs and their outputs, and the Lean files, are in the ancillary folder \texttt{anc/}.

\subsection{Formal verification}\label{sec:lean}

After the first version of this paper was posted, Theorem~\ref{thm:main} and Corollary~\ref{cor:warped} were formalised in the proof assistant Lean~4 (version 4.36.0) with the library Mathlib (revision \texttt{v4.36.0}). The formalisation was carried out by the AI system GPT-6.3 Astra (``Ultra'' setting, run through the Codex command-line tool) in one unattended run of about four hours on 31 December 2026, which treated this paper and its sequel \cite{P3} together. The files are in \texttt{anc/lean/}. The part that belongs to this paper is the library \texttt{Lumpy}: about $6500$ lines of Lean in $89$ files. It is built on the library \texttt{BigBang} of the formal verification of \cite{P1} (about $6000$ lines in $61$ files), which is included unchanged. The library \texttt{Kasner} ($140$ files) belongs to \cite{P3}.

\paragraph{How the check was set up.} The definitions and the statements to be proved were written first and frozen by checksum before the proofs were written: \texttt{Lumpy/Defs.lean} and \texttt{Lumpy/Statement.lean}, $179$ lines together. They use the formal definitions of an extension and of a past boundary point from \texttt{BigBang/Defs.lean}, which are those of \cite{P1} and were not changed. The two files were written by the same system, following a brief by Claude that prescribed their content, and were reviewed by a separate agent of that system which saw only the statement files and the first section of the brief. A gate program (\texttt{tools/verify.py}) deletes all build products, recompiles each check file with everything it imports, rejects \texttt{sorry} and a list of other escape words, verifies that the library is at the pinned revision with no file changed, and verifies that each checked theorem depends on no axioms other than the three standard ones (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). After the run had ended, Claude ran this gate in full, in the folder of the run and again on a copy of the files as they are in \texttt{anc/lean/}; all seven stages passed, of which the first three concern this paper. Claude also compared the frozen files line by line with Definition~\ref{def:class}, Theorem~\ref{thm:main} and Corollary~\ref{cor:warped}, and checked that the files of the library were identical to those of a copy that the run had not touched, apart from thirty library modules that the run compiled from unchanged sources.

\paragraph{What is machine-checked.} Each item is a Lean theorem whose statement is the frozen proposition named.
\begin{itemize}[leftmargin=2em,label=$\bullet$]
\item \emph{Theorem~\ref{thm:main}} (\texttt{Target\_lumpy}): for every $n\ge2$ and all data $(N,\tau_1,(h_\tau),\Omega)$ that satisfy Definition~\ref{def:class}, the spacetime $\bigl((0,\tau_1)\times N,\ \Omega^2(-\dd\tau^2+h_\tau)\bigr)$ is not past $C^0$-extendible. In the formal text $N$ is a Hausdorff connected smooth manifold modelled on $\R^n$ (second countability is not assumed). Condition~(i) asks, in every chart of the maximal atlas, that the components of $h_\tau$ be twice continuously differentiable on $[0,\tau_1)$ times the image of the chart, the derivatives being taken within that set. The distance of $h_0$ is the infimum of the lengths of $C^1$ curves, and completeness means that every sequence that is a Cauchy sequence for this distance converges in $N$. Conditions (ii) and (iii) are as stated. An extension and a past boundary point are as in Definitions~\ref{def:ext} and~\ref{def:past}, in the formal version described in \cite[Section~1.5]{P1}; that the curve is future directed inside the model is expressed by the positivity of the derivative of $\tau$ along it.
\item \emph{Corollary~\ref{cor:warped}} (\texttt{Target\_warped}): for every $n\ge2$, every Hausdorff connected $N$ with a complete, positive definite $h$ of class $C^2$, every $t_1\in(0,\infty]$, and every $a$ that is $C^2$ and positive on $(0,t_1)$ with $a(t)/t^p\to a_0>0$ as $t\to0^+$ for some $0<p<1$, the spacetime $\bigl((0,t_1)\times N,\ -\dd t^2+a(t)^2h\bigr)$ is not past $C^0$-extendible. The formal proof works with this metric and with smooth embeddings directly, and does not use Remark~\ref{rem:c1}.
\item \emph{A special case} (\texttt{Target\_lumpy\_coord}): Theorem~\ref{thm:main} for $N=\R^n$. It is contained in the first item and was an intermediate stage of the run.
\item \emph{Two calibrations} (\texttt{Calib\_lumpy\_one\_dim}, \texttt{Calib\_lumpy\_example}). With the same formal definitions, the data $N=\R$, $h_\tau=\dd x^2$, $\Omega=\tau$, $\tau_1=\infty$ satisfy Definition~\ref{def:class} with $n=1$, and their spacetime $\tau^2(-\dd\tau^2+\dd x^2)$ \emph{is} past $C^0$-extendible; this is the case $m=1$ of the example with $n=1$ in Section~\ref{sec:limits}. And the data $N=\R^2$, $h_\tau=(2+\sin x_1+\tau)\,|\dd x|^2$, $\Omega=\tau(1+\tau)(2+\cos x_2)$, $\tau_1=\infty$ satisfy Definition~\ref{def:class}. So the formal notion of extendibility is not vacuous, the hypothesis $n\ge2$ is needed in the formal statement as well, and the formal class contains metrics that are neither homogeneous nor independent of time.
\end{itemize}

\paragraph{What is not.} The formal proof of Theorem~\ref{thm:main} is not a transcription of the proof printed here. It keeps the first step, the reduction of Section~\ref{sec:end} (along the curve the time tends to $0$ and the spatial point converges), and the comparison of the cones of a continuous metric with those of a constant one in a small chart. It replaces the comparison of volume with time separation (Sections~\ref{sec:aux} to~\ref{sec:proof}) by an argument that uses time separations only, the five-point test of the formal proof of \cite{P1}. That test takes three points that become pairwise null separated in the limit and two comparison points; in a continuous extension the limits of the rescaled squared separations would have to satisfy a determinant identity that holds for three pairwise null-separated points of a Lorentzian vector space, and with the power law of condition~(iii) they do not. Where the proof printed here controls the regular metric $-\dd\tau^2+h_\tau$ uniformly in the boost by rest-frame charts (Proposition~\ref{prop:rest}), the formal proof joins the two points concerned by a geodesic of that metric, obtained from a boundary value problem, and corrects the spatial displacement by a rank-one map built from the change of the momentum along the geodesic, which cancels the term that is linear in the error of the metric. The argument is described in \texttt{anc/lean/REPORT.md}. Hence the formal check confirms the statements of Theorem~\ref{thm:main} and Corollary~\ref{cor:warped}. It does not certify the arguments of Sections~\ref{sec:aux} to~\ref{sec:proof} as written, in particular not Proposition~\ref{prop:rest} or the estimates of Section~\ref{sec:model}; these remain checked by AI referees only. Not formalised at all: Corollaries~\ref{cor:homog}, \ref{cor:gauge} and~\ref{cor:szekeres}; the list of solutions of Section~\ref{sec:sources}; Remarks~\ref{rem:c1} and~\ref{rem:boundary}; and the excluded cases of Section~\ref{sec:limits} other than the calibration above (that is, $m=0$, and $n=1$ with $m\neq1$). That the frozen definitions say what Definition~\ref{def:class} says was judged by AI systems only: by the system that wrote them, by its separate reviewer, and by Claude. The comparison is recorded in \texttt{anc/lean/AUDIT.md}. No human has read the formal statements or the formal proofs.

\subsection{Conventions}\label{sec:conv}

Let $(M,g)$ be the spacetime of a conformally regular power-law big bang. A \emph{timelike path} in $M$ is a piecewise $C^1$ curve all of whose one-sided tangent vectors are timelike and future directed. For $P,R\in M$ we write $P\ll R$ if there is a timelike path in $M$ from $P$ to $R$, and put $I(P,R)=\{B\in M:\ P\ll B\ll R\}$. This set is open: in a chart around $B$, the last straight piece of a path into $B$ and the first piece of a path out of $B$ can be redirected to any point $B'$ close to $B$ (after replacing the ends of the two paths by short coordinate segments, which are timelike by continuity), and they remain timelike because the condition on the tangent is open. For $P\ll R$, $T(P,R)$ is the supremum of the $g$-lengths of the timelike paths in $M$ from $P$ to $R$, and $V(P,R)$ is the volume of $I(P,R)$ with respect to the volume measure of $g$. Throughout,
\[
\nu=\frac{n+1}{2},\qquad b=2m+1,\qquad c_n=\frac{\omega_n}{(n+1)2^n},\qquad \ell=\ell_{n,m}=\frac{b^\nu\,\Be(b\nu,\nu)}{\Be(\nu,\nu)},
\]
where $\omega_k$ is the volume of the unit ball in $\R^k$ and $\Be$ is the beta function. In \cite{P1} the number $\nu$ is called $h$. Points of $\R^{1+n}=\R\times\R^n$ are written $(x_0,\vec x)$ or $(t,X)$; $\eta=\operatorname{diag}(-1,1,\dots,1)$ is the Minkowski form, $|\cdot|$ the Euclidean norm, and $\|\cdot\|$ the corresponding operator norm of bilinear forms and matrices. $B_r$ is the open ball of radius $r$ about $0$ in $\R^n$.

\section{Cones and flat diamonds}\label{sec:flat}

\begin{lemma}\label{lem:cone}
Let $k$ be a symmetric bilinear form on $\R^{1+n}$ with $\|k-\eta\|\le e\le1/8$, and put $L=L_e=\sqrt{(1+e)/(1-e)}\le6/5$. For $U=(a,\vec b)\in\R\times\R^n$,
\begin{equation}\label{eq:cone}
(1-e)\bigl(a^2-L^2|\vec b|^2\bigr)\ \le\ -k(U,U)\ \le\ (1+e)\bigl(a^2-|\vec b|^2/L^2\bigr).
\end{equation}
Consequently:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $k$ is a Lorentzian form; every $k$-timelike vector has $a\neq0$ and $|\vec b|<L|a|$; every vector with $|\vec b|<|a|/L$ is $k$-timelike; and the $k$-timelike vectors with $a>0$ form one of the two components of the set of $k$-timelike vectors.
\item The matrix of $k$ in the standard basis satisfies $(1-e)^\nu\le\sqrt{|\det k|}\le(1+e)^\nu$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $|k(U,U)-\eta(U,U)|\le e(a^2+|\vec b|^2)$ and $-\eta(U,U)=a^2-|\vec b|^2$, we get $-k(U,U)\le(1+e)a^2-(1-e)|\vec b|^2$ and $-k(U,U)\ge(1-e)a^2-(1+e)|\vec b|^2$, which is \eqref{eq:cone}. The form $k$ is negative on $(1,0)$ and positive definite on $\{a=0\}$, so it has signature $(1,n)$. The other statements of (a) follow from \eqref{eq:cone}; the set of timelike vectors of a Lorentzian form has two components, and the sign of $a$, which does not vanish on it, separates them. For (b), the eigenvalues of the symmetric matrix of $k$ differ from those of $\eta$ by at most $e$, so one of them lies in $[-1-e,-1+e]$ and $n$ of them lie in $[1-e,1+e]$, and $n+1=2\nu$.
\end{proof}

For $L>0$ and $p,q\in\R^{1+n}$ let
\[
\cD_L(p,q)=\bigl\{x\in\R^{1+n}:\ |\vec x-\vec p|<L(x_0-p_0),\ \ |\vec q-\vec x|<L(q_0-x_0)\bigr\}
\]
be the flat diamond with tips $p,q$ whose cones have slope $L$.

\begin{lemma}\label{lem:diamond}
Let $q-p=(l,z)$ with $l>0$. If $|z|<Ll$, the Lebesgue measure of $\cD_L(p,q)$ is $c_nL^n\bigl(l^2-|z|^2/L^2\bigr)^\nu$. If $|z|\ge Ll$, the set $\cD_L(p,q)$ is empty.
\end{lemma}

\begin{proof}
The map $(x_0,\vec x)\mapsto(x_0,\vec x/L)$ sends $\cD_L(p,q)$ to a diamond with cones of slope $1$ and tips at separation $(l,z/L)$, and divides the measure by $L^n$. So let $L=1$. If $|z|\ge l$ the two cones do not meet. If $|z|<l$, a Lorentz boost, which has determinant $1$ and preserves the cones, takes the separation to $(\sqrt{l^2-|z|^2},0)$, and a dilation reduces to the separation $(1,0)$. The measure of $\cD_1(0,(1,0))$ is $2\int_0^{1/2}\omega_nt^n\,\dd t=\omega_n/((n+1)2^n)=c_n$.
\end{proof}

For $0\le v<1$ and $\gamma=(1-v^2)^{-1/2}$ let $\Lambda_v$ be the boost
\[
\Lambda_v(t,X_1,X')=\bigl(\gamma(t+vX_1),\ \gamma(vt+X_1),\ X'\bigr),\qquad (t,X_1,X')\in\R\times\R\times\R^{n-1}.
\]
It preserves $\eta$, its matrix is symmetric with eigenvalues $\gamma(1+v)$, $\gamma(1-v)$ and $1$ (the last with multiplicity $n-1$), so $\|\Lambda_v\|=\gamma(1+v)\le2\gamma$, and $\Lambda_v\Lambda_w=\Lambda_{v'}$ with $v'=(v+w)/(1+vw)$.

\section{The end of a past boundary curve}\label{sec:end}

Let $(M,g)$ be the spacetime of a conformally regular power-law big bang, with $n\ge1$, and let $d_0$ be the distance function of $h_0$ on $N$: $d_0(x,x')$ is the infimum of the $h_0$-lengths of the piecewise $C^1$ curves from $x$ to $x'$.

\begin{lemma}\label{lem:speed}
Let $(\tau,x)$ and $(\tau',x')$ be two points on a timelike path in $M$, the first one earlier on the path. Then $\tau<\tau'$. If $\tau_2\in(0,\tau_1)$, $\lambda$ is a constant as in \textup{(ii)} of Definition~\ref{def:class} for $\tau_2$, and $\tau'\le\tau_2$, then $d_0(x,x')\le(\tau'-\tau)/\lambda$.
\end{lemma}

\begin{proof}
Write the path as $s\mapsto(\tau(s),x(s))$. Its tangents are timelike and future directed, so $\dot\tau>0$ and $h_\tau(\dot x,\dot x)<\dot\tau^2$ for the one-sided derivatives. Between the two points the time coordinate is at most $\tau_2$, so by (ii), $h_0(\dot x,\dot x)^{1/2}\le\lambda^{-1}h_\tau(\dot x,\dot x)^{1/2}<\dot\tau/\lambda$. Integrate.
\end{proof}

\begin{lemma}\label{lem:compact}
For $x_0\in N$, $\rho\ge0$ and $0<\alpha\le\beta'<\tau_1$ the set $[\alpha,\beta']\times\{x\in N: d_0(x_0,x)\le\rho\}$ is a compact subset of $M$.
\end{lemma}

\begin{proof}
The distance $d_0$ of the continuous Riemannian metric $h_0$ induces the manifold topology of $N$ and makes $N$ a length space. This space is locally compact and, by (ii), complete. By the Hopf--Rinow theorem for length spaces \cite[Part~I, Proposition~3.7]{BH} its closed bounded subsets are compact.
\end{proof}

For the rest of Sections~\ref{sec:end} to~\ref{sec:proof} we fix a $C^0$-extension $\iota:M\to\Mt$, in the wider sense of Remark~\ref{rem:c1}, a point $\tilde p\in\partial^-\iota(M)$ and a curve $\tilde\gamma$ as in Definition~\ref{def:past}. The aim is a contradiction when $n\ge2$.

The differential of $\iota$ is injective, because $\iota^*\gt=g$ is non-degenerate. As $M$ and $\Mt$ have the same dimension, $\iota$ is a local $C^1$ diffeomorphism. So $\iota(M)$ is open in $\Mt$ and $\iota$ is a $C^1$ diffeomorphism onto $\iota(M)$. \emph{We identify $M$ with $\iota(M)$.} Then $M$ is an open subset of $\Mt$, $\gt=g$ on $M$, the boundary point $\tilde p$ is not in $M$, and $\tilde\gamma|_{(0,1]}$ is a future-directed timelike curve in $M$. We also fix a number $\tau_2\in(0,\tau_1)$ that is larger than the time coordinate of $\tilde\gamma(1)$, and from now on $\lambda$ is a constant as in (ii) for this $\tau_2$. Lemma~\ref{lem:speed} will only be applied to paths on which $\tau\le\tau_2$.

\begin{lemma}\label{lem:limit}
Write $\tilde\gamma(s)=(\tau(s),x(s))$ for $0<s\le1$. Then $\tau(s)\to0$ as $s\to0$, and $x(s)$ converges in $N$ to a point $y$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:speed}, $\tau(s)$ is increasing in $s$, so it has a limit $\tau_0\in[0,\tau_2)$ as $s\to0$, and $d_0(x(s),x(s'))\le|\tau(s)-\tau(s')|/\lambda$. Hence $x(s)$ is a Cauchy family for $s\to0$ and converges to some $y\in N$, since $d_0$ is complete. If $\tau_0>0$, then $\tilde\gamma(s)\to(\tau_0,y)\in M$ as $s\to0$. But $\tilde\gamma(s)\to\tilde p\notin M$, and limits in the Hausdorff space $\Mt$ are unique. So $\tau_0=0$.
\end{proof}

\begin{lemma}\label{lem:chart}
Let $\kappa=\bigl(-\gt(\tilde\gamma'(0),\tilde\gamma'(0))\bigr)^{1/2}$ and $\sigma(s)=\tilde\gamma(s/\kappa)$. There are numbers $s_0\in(0,\kappa]$ and $r_0>0$ and a $C^1$ diffeomorphism $\varphi$ from an open neighbourhood of $\tilde p$ in $\Mt$ onto $(-s_0,s_0)\times B_{r_0}$ such that $\varphi(\tilde p)=0$, $\varphi(\sigma(s))=(s,0)$ for $0\le s<s_0$, and the components $\kt$ of $\gt$ with respect to $\varphi$ are continuous functions with $\kt(0)=\eta$.
\end{lemma}

\begin{proof}
Let $\psi$ be a smooth chart of $\Mt$ around $\tilde p$ with $\psi(\tilde p)=0$. In this chart let $u_0=(\psi\circ\sigma)'(0)$, a unit timelike vector for $\gt_{\tilde p}$, and choose $u_1,\dots,u_n$ so that $(u_0,\dots,u_n)$ is an orthonormal basis for $\gt_{\tilde p}$. Put $\zeta(s)=\psi(\sigma(s))$ for $s\ge0$ and $\zeta(s)=su_0$ for $s<0$; this is a $C^1$ curve. The map $\Theta(s,z)=\zeta(s)+\sum_{i\ge1}z_iu_i$ is $C^1$ near $0$ and its differential at $0$ has the columns $u_0,\dots,u_n$. By the inverse function theorem it is a $C^1$ diffeomorphism between neighbourhoods of $0$, and $\varphi=\Theta^{-1}\circ\psi$ has the stated properties: the components of $\gt$ with respect to $\varphi$ are $\gt(\partial_a\Theta,\partial_b\Theta)$, which are continuous and equal to $\eta_{ab}$ at $0$.
\end{proof}

From now on the domain of $\varphi$ is identified with $(-s_0,s_0)\times B_{r_0}$. Thus $\tilde p=0$, $\sigma(s)=(s,0)$, and on the part of $M$ that lies in this chart the metric $g$ has the components $\kt$; in particular lengths of curves are computed with $\kt$, and the $g$-volume of a measurable set $E$ is $\int_E\sqrt{|\det\kt|}\,\dd x$. A point of $M$ in the chart has, besides its chart coordinates, its product coordinates $(\tau,x)$; the two are related by a $C^1$ diffeomorphism.

\section{The regular metric near the limit point}\label{sec:aux}

Put $\gh=-\dd\tau^2+h_\tau$ on $M$, so that $g=\Omega^2\gh$. A curve in $M$ is a timelike path for $g$ if and only if it is one for $\gh$. In this section we extend $\gh$ across $\tau=0$ near the point $y$ of Lemma~\ref{lem:limit} and collect what we need about its exponential map. This auxiliary extension is a device for computing in $M$; it is not related to $\Mt$.

Fix a coordinate chart of $N$ around $y$ and identify its domain with an open set $O'\subset\R^n$. Let $O\ni y$ be an open ball whose closure is a compact subset of $O'$, and let $\varepsilon_0'>0$ with $3\varepsilon_0'<\tau_1$. For $x\in O'$ put
\[
\hat h_\tau=h_\tau\quad(0\le\tau<\varepsilon_0'),\qquad \hat h_\tau=6h_{-\tau}-8h_{-2\tau}+3h_{-3\tau}\quad(-\varepsilon_0'<\tau<0).
\]
Since $6-8+3=1$, $-6+16-9=1$ and $6-32+27=1$, the components of $\hat h$ and their partial derivatives of order at most $2$ in $(\tau,x)$ have the same limits from both sides of $\tau=0$. So $\hat h$ is of class $C^2$ on $(-\varepsilon_0',\varepsilon_0')\times O'$. It is positive definite for $\tau\ge0$, hence there is $\varepsilon_0\in(0,\varepsilon_0')$ such that it is positive definite on a neighbourhood of the compact set $[-\varepsilon_0,\varepsilon_0]\times\overline O$. We put
\[
\cP=(-\varepsilon_0,\varepsilon_0)\times O,\qquad \gh=-\dd\tau^2+\hat h_\tau\ \text{ on }\cP,\qquad o=(0,y).
\]
This is a $C^2$ Lorentzian metric on a neighbourhood of the closure of $\cP$ in $\R^{1+n}$, time-oriented by $\partial_\tau$, which agrees with the old $\gh$ on $\cP^+=\cP\cap\{\tau>0\}\subset M$. Along a future-directed timelike curve of $(\cP,\gh)$ the coordinate $\tau$ increases strictly. The Christoffel symbols $\Gamma$ of $\gh$ are $C^1$ and its curvature tensor is continuous. We write $|\cdot|$ for the Euclidean norm in the coordinates $(\tau,x)$ of $\cP$, both for points and for tangent vectors.

\begin{lemma}\label{lem:exp}
There are open neighbourhoods $\cP_2\subset\cP_1\subset\cP$ of $o$ and a number $\delta_1>0$ such that:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item for $A\in\cP_1$ and $|V|<\delta_1$ the $\gh$-geodesic $r\mapsto\exp_A(rV)$ is defined on $[0,1]$ and stays in $\cP$, and the map $(r,A,V)\mapsto\bigl(\exp_A(rV),\partial_r\exp_A(rV)\bigr)$ is of class $C^1$;
\item the map $(A,V)\mapsto(A,\exp_AV)$ is a $C^1$ diffeomorphism from $\cP_1\times\{|V|<\delta_1\}$ onto an open subset of $\cP\times\cP$ that contains $\cP_2\times\cP_2$.
\end{enumerate}
For $A,B\in\cP_2$ we write $\log_AB$ for the vector $V$ with $|V|<\delta_1$ and $\exp_AV=B$. It is a $C^1$ function of $(A,B)$, $\log_AA=0$, and the differential of $B\mapsto\log_AB$ at $B=A$ is the identity.
\end{lemma}

\begin{proof}
The geodesic equation $\ddot x^i=-\Gamma^i_{jk}(x)\dot x^j\dot x^k$ is a first-order system for $(x,\dot x)$ with $C^1$ right-hand side, so its solutions are $C^1$ functions of the parameter and the initial data \cite[Theorem~V.3.1]{Ha}. The solutions with $V=0$ are constant; by continuous dependence the solutions with $A$ near $o$ and $|V|$ small exist on $[0,1]$ and stay in $\cP$. This gives (a). Since $\exp_A(rV)$ is the position at parameter $r$ of the geodesic with initial velocity $V$, the differential of $V\mapsto\exp_AV$ at $V=0$ is the identity. So the differential of $(A,V)\mapsto(A,\exp_AV)$ at $(o,0)$ is invertible, and (b) follows from the inverse function theorem.
\end{proof}

\begin{lemma}[Gauss lemma]\label{lem:gauss}
Let $A\in\cP_2$, let $c:[\alpha,\beta']\to\cP_2$ be a $C^1$ curve, and put $V(t)=\log_Ac(t)$ and $W(t)=\partial_r\exp_A(rV(t))|_{r=1}$. Then $\gh(W(t),W(t))=\gh_A(V(t),V(t))$ and
\[
\frac{\dd}{\dd t}\,\gh_A\bigl(V(t),V(t)\bigr)=2\,\gh_{c(t)}\bigl(W(t),c'(t)\bigr).
\]
\end{lemma}

\begin{proof}
Let $\Phi(r,t)=\exp_A(rV(t))$. Since $|V(t)|<\delta_1$ on the compact interval $[\alpha,\beta']$, the map $\Phi$ is defined for $r$ in an open interval that contains $[0,1]$, and by Lemma~\ref{lem:exp}, $\Phi$ and $\partial_r\Phi$ are $C^1$ functions of $(r,t)$ there. Hence $\partial_t\partial_r\Phi$ exists and is continuous, and therefore $\partial_r\partial_t\Phi$ exists and equals it. At the end points of $[\alpha,\beta']$ the derivatives with respect to $t$ are one-sided, and the formulas below hold there by continuity. Since $r\mapsto\Phi(r,t)$ is a geodesic, $\gh(\partial_r\Phi,\partial_r\Phi)$ does not depend on $r$; this gives the first claim, and $\gh_A(V,V)=\int_0^1\gh(\partial_r\Phi,\partial_r\Phi)\,\dd r$. Write $\nabla_r,\nabla_t$ for the covariant derivatives along the coordinate curves. Then $\nabla_t\partial_r\Phi=\nabla_r\partial_t\Phi$ by the symmetry of $\Gamma$ and the equality of the mixed derivatives, and $\nabla_r\partial_r\Phi=0$. So
\[
\frac{\dd}{\dd t}\gh_A(V,V)=2\int_0^1\gh(\nabla_r\partial_t\Phi,\partial_r\Phi)\,\dd r=2\int_0^1\partial_r\bigl[\gh(\partial_t\Phi,\partial_r\Phi)\bigr]\dd r=2\,\gh(\partial_t\Phi,\partial_r\Phi)\Big|_{r=0}^{r=1}.
\]
At $r=0$, $\partial_t\Phi=0$; at $r=1$, $\partial_t\Phi=c'(t)$ and $\partial_r\Phi=W(t)$.
\end{proof}

\begin{lemma}\label{lem:log}
Let $A\in\cP_2$ and let $c:[0,1]\to\cP_2$ be a future-directed timelike path of $(\cP,\gh)$ with $c(0)=A$. Then $\log_Ac(t)$ is timelike and future directed for $\gh_A$, for every $t\in(0,1]$.
\end{lemma}

\begin{proof}
Let $V(t)=\log_Ac(t)$ and $q(t)=\gh_A(V(t),V(t))$. The curve $V$ is piecewise $C^1$ with $V(0)=0$ and right derivative $c'(0^+)$ at $0$, by the last statement of Lemma~\ref{lem:exp}. As $c'(0^+)$ lies in the open cone of future-directed timelike vectors of $\gh_A$, so does $V(t)$ for small $t>0$. Let $t_*$ be the supremum of the $t\in(0,1]$ such that $V(t')$ lies in this cone for all $t'\in(0,t)$, and suppose that $V(t_*)$ does not lie in it. Then $q<0$ on $(0,t_*)$ and $q(t_*)=0$, so the left derivative of $q$ at $t_*$ is non-negative. On the other hand $V(t_*)\neq0$, because $\tau(c(t_*))>\tau(A)$. So $V(t_*)$ is a non-zero limit of future-directed timelike vectors, hence null and future directed. The geodesic $r\mapsto\exp_A(rV(t_*))$ then has null, future-directed tangents, so the vector $W(t_*)$ of Lemma~\ref{lem:gauss} is null, non-zero and future directed, while the left tangent $c'(t_*^-)$ is timelike and future directed. Therefore $\gh(W(t_*),c'(t_*^-))<0$, and by Lemma~\ref{lem:gauss}, applied on a $C^1$ piece of $c$ that ends at $t_*$, the left derivative of $q$ at $t_*$ is negative. This is a contradiction, so $V(t_*)$ lies in the cone. If $t_*<1$, then, the cone being open and $V$ continuous, $V(t)$ would lie in it for $t$ slightly larger than $t_*$, against the choice of $t_*$. Hence $t_*=1$, and $V(t)$ is timelike and future directed for all $t\in(0,1]$.
\end{proof}

\begin{lemma}[Radial replacement]\label{lem:homotopy}
Let $c:[0,1]\to\cP_2\cap\{\tau>0\}$ be a timelike path in $M$ with $c(0)=A$. For $a\in(0,1]$ let
\[
c_a(t)=\exp_A\bigl(\tfrac ta\log_Ac(a)\bigr)\ \ (0\le t\le a),\qquad c_a(t)=c(t)\ \ (a\le t\le1),
\]
and let $c_0=c$. Then every $c_a$ is a timelike path in $M$ from $A$ to $c(1)$ that lies in $\cP$, the map $(a,t)\mapsto c_a(t)$ is continuous on $[0,1]^2$, and $c_1$ is the geodesic $t\mapsto\exp_A(t\log_Ac(1))$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:log} the vector $\log_Ac(a)$ is timelike and future directed. The geodesic with this initial direction has timelike tangents of constant length, which are future directed by continuity. It lies in $\cP$ by Lemma~\ref{lem:exp}, and $\tau$ increases along it from the value $\tau(A)>0$, so it lies in $\cP^+\subset M$. Hence $c_a$ is a timelike path in $M$. For the continuity at $a=0$ note that $\log_Ac(a)\to0$ as $a\to0$, so that $c_a(t)$ and $c(t)$ are uniformly close to $A$ for $0\le t\le a$.
\end{proof}

Thus any two timelike paths in $M$ from $A$ to the same point that lie in $\cP_2$ can be deformed into each other through timelike paths in $M$ with the same end points: both can be deformed into the same geodesic.

\begin{lemma}\label{lem:local}
There is $S_0\in(0,s_0)$ such that for all $0<s<S<S_0$, with $A=\sigma(s)$ and $Q=\sigma(S)$, every timelike path in $M$ from $A$ to $Q$, and every timelike path in $M$ from $A$ to a point $q\in I(A,Q)$, lies in $\cP_2$.
\end{lemma}

\begin{proof}
Choose $\varepsilon_2,\rho_2>0$ such that $\cP_2$ contains all $(\tau,x)$ with $0\le\tau<\varepsilon_2$ and $d_0(x,y)<\rho_2$. By Lemma~\ref{lem:limit} there is $S_0$ such that the product coordinates $(\tau,x)$ of $\sigma(s)$ satisfy $\tau<\min(\varepsilon_2,\lambda\rho_2/2)$ and $d_0(x,y)<\rho_2/2$ for $0<s<S_0$. By Lemma~\ref{lem:speed}, a point $(\tau,x)$ on a timelike path from $A$ to $Q$ has $\tau(A)\le\tau\le\tau(Q)$ and $d_0(x,x(A))\le\tau(Q)/\lambda<\rho_2/2$. A timelike path from $A$ to $q\in I(A,Q)$ is part of a timelike path from $A$ to $Q$.
\end{proof}

\section{The extension chart forces the flat ratio}\label{sec:chart}

This section follows \cite[Sections~3 and~4]{P1}; the only change is that the deformation of timelike paths is now Lemma~\ref{lem:homotopy}.

Choose $s_*\in(0,s_0)$ with $2s_*<r_0$ such that $\|\kt(x)-\eta\|\le1/8$ for all $x$ with $|x_0|\le s_*$ and $|\vec x|\le2s_*$. As $\sigma(s_*)\in M$, $M$ is open and $\tau(\sigma(s_*))<\tau_2$, there is $r\in(0,2s_*]$ such that the \emph{lid} $\Delta=\{s_*\}\times\overline B_r$ is contained in $M$ and $\tau<\tau_2$ on $\Delta$. Put
\[
Z=(-s_*,s_*)\times B_r .
\]
A piecewise $C^1$ path in $Z$ is called \emph{upward} if its one-sided tangents are $\kt$-timelike and have positive $x_0$-component. For $x\in Z$ let $\Sigma_x$ be the vertical segment from $x$ to the point $(s_*,\vec x)$ of the lid, and let $W$ be the set of $x\in Z$ with $\Sigma_x\subset M$.

\begin{lemma}\label{lem:W}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $W$ is open and contains $\sigma(s)$ for $0<s<s_*$.
\item At every point of $W\cup\Delta$ the vector $\partial_0$ is timelike and future directed in $M$. Hence at these points a $\kt$-timelike vector is future directed in $M$ if and only if its $x_0$-component is positive.
\item $\tau\le B:=\max_\Delta\tau<\tau_2$ on $W$.
\item Let $0<s<s_*$. Every upward path in $Z$ that starts at $\sigma(s)$ lies in $W$, and it is a timelike path in $M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Each $\Sigma_x$ is compact and $M$ is open. The segment $\Sigma_{\sigma(s)}=\sigma([s,s_*])$ lies in $M$.

(b) By Lemma~\ref{lem:cone}, $\partial_0$ is $\kt$-timelike on $Z\cup\Delta$. Two timelike vectors at a point of $M$ are never orthogonal, so the sign of $g(\partial_0,\partial_\tau)$ is a locally constant function on the part of $M$ in $Z\cup\Delta$. At $\sigma(s_*)$ the vector $\partial_0=\sigma'(s_*)$ is future directed. Since $\Delta$ is connected and lies in $M$, $\partial_0$ is future directed on $\Delta$; since each $\Sigma_x$ with $x\in W$ is connected, lies in $M$ and ends on $\Delta$, the same holds on $W$. The second statement follows from Lemma~\ref{lem:cone}(a).

(c) For $x\in W$ the segment $\Sigma_x$ is, by (b), a timelike path in $M$ from $x$ to a point of $\Delta$. Apply Lemma~\ref{lem:speed}.

(d) Let $c:[0,1]\to Z$ be upward with $c(0)=A=\sigma(s)$, and let $t_*$ be the supremum of the $t$ with $c([0,t])\subset W$; $t_*>0$ by (a). For $t<t_*$ the path $c|_{[0,t]}$ followed by $\Sigma_{c(t)}$ is, by (b), a timelike path in $M$ that starts at $A$. By Lemma~\ref{lem:speed} and (c) it lies in the set $[\tau(A),B]\times\{x:\ d_0(x(A),x)\le(B-\tau(A))/\lambda\}$, which is compact by Lemma~\ref{lem:compact} and therefore closed in the Hausdorff space $\Mt$. Each point of $\Sigma_{c(t_*)}$ is a limit of points of the segments $\Sigma_{c(t)}$, $t\uparrow t_*$. So $\Sigma_{c(t_*)}$ lies in that compact subset of $M$, that is, $c(t_*)\in W$. As $W$ is open, $t_*=1$ and $c([0,1])\subset W$. By (b), $c$ is a timelike path in $M$.
\end{proof}

For $0<S<\min(s_*,r/2)$ let $K_S=[0,S]\times\overline B_{2S}$, a compact subset of $Z$.

\begin{lemma}[Confinement]\label{lem:conf}
Let $0<s<S<S_1:=\min(S_0,s_*,r/2)$, $A=\sigma(s)$ and $Q=\sigma(S)$. Every timelike path in $M$ from $A$ to $Q$, and every timelike path in $M$ from $A$ to a point $q\in I(A,Q)$, is an upward path in $K_S$.
\end{lemma}

\begin{proof}
Let $c$ be a timelike path in $M$ from $A$ to $Q$, parametrised by $[0,1]$, and let $c^{\rm ax}(t)=\sigma(s+t(S-s))$. Both lie in $\cP_2$ by Lemma~\ref{lem:local}. By Lemma~\ref{lem:homotopy} there is a continuous family $(b_a)_{0\le a\le2}$ of timelike paths in $M$ from $A$ to $Q$ with $b_0=c^{\rm ax}$ and $b_2=c$: put $b_a=(c^{\rm ax})_a$ for $a\le1$ and $b_a=c_{2-a}$ for $a\ge1$. Let $\mathcal J$ be the set of $a$ with $b_a([0,1])\subset Z$. Then $0\in\mathcal J$, and $\mathcal J$ is open in $[0,2]$ because $Z$ is open and $[0,1]$ is compact.

Let $a\in\mathcal J$. As in the proof of Lemma~\ref{lem:W}(b), the sign of $g(\partial_0,\partial_\tau)$ is locally constant on $M\cap Z$, hence constant on the connected set $b_a([0,1])$, and at $A$ the vector $\partial_0=\sigma'(s)$ is future directed. So the tangents of $b_a$, which are future directed in $M$, have positive $x_0$-component: $b_a$ is upward. By Lemma~\ref{lem:cone}(a), with $L\le6/5$, the coordinate $x_0$ increases along $b_a$ from $s$ to $S$ and $|\vec x|\le2(x_0-s)$. Hence $b_a([0,1])\subset K_S$.

It follows that $\mathcal J$ is closed: a limit of paths in the compact set $K_S$ lies in $K_S\subset Z$. So $\mathcal J=[0,2]$, and $c=b_2$ is an upward path in $K_S$. A timelike path from $A$ to $q\in I(A,Q)$ is part of a timelike path from $A$ to $Q$.
\end{proof}

\begin{proposition}[The flat ratio]\label{prop:flat}
For every $C>0$ and $\varepsilon>0$ there is $S_2\in(0,S_1)$ such that for all $0<s<S<S_2$, with $A=\sigma(s)$ and $Q=\sigma(S)$, and all $q\in I(A,Q)\cup\{Q\}$ with $T(A,q)\ge CS$,
\[
\Bigl|\frac{V(A,q)}{c_n\,T(A,q)^{n+1}}-1\Bigr|\le\varepsilon .
\]
Moreover $T(A,Q)\ge S/3$ if $s\le S/2$.
\end{proposition}

\begin{proof}
Let $e=e_S$ be the supremum of $\|\kt-\eta\|$ over $K_S$. Then $e_S\le1/8$, and $e_S\to0$ as $S\to0$ because $\kt$ is continuous with $\kt(0)=\eta$. Let $L=L_e$. Let $q\in I(A,Q)\cup\{Q\}$ and write $q-A=(l,z)$ in the chart; by Lemma~\ref{lem:conf}, $0<l\le S$ and $|z|\le2S$. Put
\[
B_+=l^2-|z|^2/L^2,\qquad B_-=l^2-L^2|z|^2 .
\]

\emph{Upper bounds.} Let $c$ be a timelike path in $M$ from $A$ to $q$. By Lemma~\ref{lem:conf} it is an upward path in $K_S$, so we can parametrise it by $x_0\in[s,s+l]$, with velocity $\vec v=\dd\vec x/\dd x_0$, $|\vec v|<L$. By \eqref{eq:cone} and the concavity of $\vec u\mapsto\sqrt{1-|\vec u|^2/L^2}$ on the ball $|\vec u|<L$ (Jensen's inequality), its length is at most
\[
\sqrt{1+e}\int_s^{s+l}\sqrt{1-|\vec v|^2/L^2}\,\dd x_0\ \le\ \sqrt{1+e}\;l\,\sqrt{1-|z|^2/(lL)^2}=\sqrt{(1+e)B_+}\, .
\]
Every point of $I(A,q)$ lies on such a path, hence in the flat diamond $\cD_L(A,q)$. By Lemmas~\ref{lem:cone}(b) and~\ref{lem:diamond},
\begin{equation}\label{eq:upper}
T(A,q)\le\sqrt{(1+e)B_+}\,,\qquad V(A,q)\le(1+e)^\nu c_nL^nB_+^\nu .
\end{equation}

\emph{Lower bounds.} Suppose $B_->0$. Let $x\in\cD_{1/L}(A,q)$. The two straight segments from $A$ to $x$ and from $x$ to $q$ have velocities of norm less than $1/L$, they lie in $K_S$ because $\overline B_{2S}$ is convex, and so they are $\kt$-timelike by Lemma~\ref{lem:cone}(a). Thus they form an upward path in $Z$ from $A$, which is a timelike path in $M$ by Lemma~\ref{lem:W}(d). Hence $\cD_{1/L}(A,q)\subset I(A,q)$. In the same way the straight segment from $A$ to $q$ is a timelike path in $M$, of length at least $\sqrt{1-e}\,\sqrt{l^2-L^2|z|^2}$ by \eqref{eq:cone}. So
\begin{equation}\label{eq:lower}
T(A,q)\ge\sqrt{(1-e)B_-}\,,\qquad V(A,q)\ge(1-e)^\nu c_nL^{-n}B_-^\nu .
\end{equation}

\emph{Conclusion.} We have $0\le B_+-B_-=|z|^2(L^2-L^{-2})\le4S^2(L^2-L^{-2})$. If $T(A,q)\ge CS$, then $B_+\ge C^2S^2/(1+e)$ by \eqref{eq:upper}, and so $B_-/B_+\ge1-4(1+e)(L^2-L^{-2})/C^2$, which is positive and tends to $1$ as $S\to0$, uniformly in $q$. Then \eqref{eq:upper} and \eqref{eq:lower} give
\[
\frac{(1-e)^\nu}{(1+e)^\nu L^n}\Bigl(\frac{B_-}{B_+}\Bigr)^{\!\nu}\ \le\ \frac{V(A,q)}{c_n\,T(A,q)^{n+1}}\ \le\ \frac{(1+e)^\nu L^n}{(1-e)^\nu}\Bigl(\frac{B_+}{B_-}\Bigr)^{\!\nu},
\]
and both bounds tend to $1$. Finally, for $q=Q$ we have $z=0$ and $l=S-s$, so $T(A,Q)\ge\sqrt{1-e}\,(S-s)\ge\sqrt{7/8}\;S/2>S/3$ if $s\le S/2$.
\end{proof}

\section{Rest-frame charts}\label{sec:rest}

We keep the notation of Section~\ref{sec:aux}. Let
\[
\Riem(X,Y,Z,W)=\gh\bigl(R(X,Y)Z,W\bigr),\qquad R(X,Y)=\nabla_X\nabla_Y-\nabla_Y\nabla_X-\nabla_{[X,Y]},
\]
be the curvature tensor of $\gh$. It is continuous, and it is antisymmetric in its first two and in its last two arguments. Since $\gh$ is a $C^2$ Lorentzian metric on a neighbourhood of the compact closure of $\cP$ (Section~\ref{sec:aux}), there are constants $C_\Gamma,C_R$ with
\[
|\Gamma(u_1,u_2)|\le C_\Gamma|u_1||u_2|,\qquad|\Riem(u_1,u_2,u_3,u_4)|\le C_R|u_1||u_2||u_3||u_4|
\]
at all points of $\cP$. Fix an open neighbourhood $\cP_3$ of $o$ whose closure is a compact subset of $\cP_2$. An \emph{adapted frame} at $A\in\cP_3$ is a $\gh_A$-orthonormal basis $(e_0,e_1,\dots,e_n)$ of the tangent space at $A$ with $e_0=\partial_\tau$. Then $e_1,\dots,e_n$ are tangent to the slice and orthonormal for $\hat h_\tau$, so there is a constant $C_0\ge1$ with $|e_a|\le C_0$ for all adapted frames at points of $\cP_3$. For $Y\in\R^{1+n}$ and $0\le v<1$ we put
\[
Y^\sharp=\sum_{a=0}^n(\Lambda_vY)^a\,e_a ;
\]
this depends on the frame and on $v$. Let $\BB=\{Y\in\R^{1+n}:|Y|<10\}$. In the following, ``constant'' means a number that depends only on $n$, on $(\cP,\gh)$ and on the choices of $\cP_1,\cP_2,\cP_3,\delta_1$. In particular constants do not depend on $A$, on the frame, on $v$ or on $D$.

\begin{lemma}\label{lem:boost}
Let $\rho$ be a $4$-linear form on $\R^{1+n}$ that is antisymmetric in its first two and in its last two arguments, with $|\rho(u_1,u_2,u_3,u_4)|\le\rho_0|u_1||u_2||u_3||u_4|$. Then for $0\le v<1$
\[
\bigl|\rho(\Lambda_vu_1,\Lambda_vu_2,\Lambda_vu_3,\Lambda_vu_4)\bigr|\le4(n+1)^2\rho_0\,\gamma^2\,|u_1||u_2||u_3||u_4| .
\]
\end{lemma}

\begin{proof}
Let $\epsilon_0,\dots,\epsilon_n$ be the standard basis. The vectors $f_+=(\epsilon_0+\epsilon_1)/\sqrt2$, $f_-=(\epsilon_0-\epsilon_1)/\sqrt2$ and $f_j=\epsilon_j$, $j\ge2$, form an orthonormal basis of eigenvectors of $\Lambda_v$, with eigenvalues $\mu_+=\gamma(1+v)$, $\mu_-=\gamma(1-v)$ and $\mu_j=1$. For basis vectors,
\[
\rho(\Lambda_vf_\alpha,\Lambda_vf_\beta,\Lambda_vf_\kappa,\Lambda_vf_\delta)=\mu_\alpha\mu_\beta\,\mu_\kappa\mu_\delta\;\rho(f_\alpha,f_\beta,f_\kappa,f_\delta),
\]
and this vanishes unless $\alpha\ne\beta$ and $\kappa\ne\delta$. For $\alpha\ne\beta$ the product $\mu_\alpha\mu_\beta$ is one of $\mu_+\mu_-=1$, $\mu_+$, $\mu_-$ and $1$, hence at most $2\gamma$. So the left side is at most $4\gamma^2\rho_0$ in absolute value. Expanding $u_1,\dots,u_4$ in the basis $(f_\alpha)$ and using that the sum of the absolute values of the $n+1$ coordinates of $u_i$ is at most $\sqrt{n+1}\,|u_i|$ gives the claim.
\end{proof}

In words: a boost can stretch a vector by the factor $\gamma(1+v)$, but it stretches a two-vector by at most the same factor, not by its square, because the two large factors cannot be used twice in an antisymmetric product and the product of the large and the small eigenvalue is $1$.

\begin{proposition}[The metric in a boosted normal chart]\label{prop:rest}
There are constants $C_1\ge1$ and $H_0\in(0,1]$ with the following property. Let $A\in\cP_3$, let $(e_a)$ be an adapted frame at $A$, let $0\le v<1$, $\gamma=(1-v^2)^{-1/2}$ and $D>0$, and suppose that $H:=D\gamma\le H_0$. Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $F(Y)=\exp_A(D\,Y^\sharp)$ is defined for $Y\in\BB$, and $F$ is a $C^1$ diffeomorphism from $\BB$ onto an open subset of $\cP$, with $F(0)=A$.
\item For all $Y=(t,X)\in\BB$,
\[
|F(Y)-A|\le C_1H,\qquad\bigl|\tau(F(Y))-\tau(A)-H\,(t+vX_1)\bigr|\le C_1H^2 .
\]
\item The symmetric bilinear forms $k(Y)=D^{-2}(F^*\gh)_Y$, $Y\in\BB$, satisfy
\[
\|k(Y)-\eta\|\le C_1H^2 .
\]
\end{enumerate}
\end{proposition}

The point is (c): the frame $(\Lambda_v)^b{}_a\,e_b$ in which $F$ is a normal coordinate system is boosted by an arbitrary amount with respect to the coordinates $(\tau,x)$, and the chart $F(\BB)$ has diameter of order $H$ in those coordinates, but only of order $D=H/\gamma$ in the directions transverse to the boost. A bound of the form $\gamma^2H^2$, which is what one gets by transforming a bound for the unboosted normal chart, would be useless.

\begin{proof}
(a), (b). We have $|Y^\sharp|\le C_0\sqrt{n+1}\,\|\Lambda_v\|\,|Y|\le C_0'\gamma|Y|$ with $C_0'=2C_0\sqrt{n+1}$, so $|DY^\sharp|\le10\,C_0'H$ for $Y\in\BB$. Let $H_0$ be so small that $10\,C_0'H_0<\min(\delta_1,1/(2C_\Gamma))$. Then (a) follows from Lemma~\ref{lem:exp}, because $Y\mapsto DY^\sharp$ is linear and injective. Let $x(r)=\exp_A(rV)$ with $V=DY^\sharp$. From $|\ddot x|\le C_\Gamma|\dot x|^2$ we get $|\dot x(r)|\le|V|/(1-C_\Gamma|V|r)\le2|V|$ on $[0,1]$, hence $|\dot x(r)-V|\le4C_\Gamma|V|^2$ and
\begin{equation}\label{eq:geo}
|x(1)-A-V|\le4C_\Gamma|V|^2,\qquad|x(1)-A|\le2|V| .
\end{equation}
Since $\dd\tau(e_0)=1$ and $\dd\tau(e_i)=0$ for $i\ge1$, the $\tau$-component of $V$ is $D(\Lambda_vY)^0=D\gamma(t+vX_1)=H(t+vX_1)$. With \eqref{eq:geo} this gives (b).

(c). Fix $Y\in\BB$ and $U\in\R^{1+n}$, and let $x(r,\epsilon)=\exp_A\bigl(rD(Y+\epsilon U)^\sharp\bigr)$ for small $|\epsilon|$. Put $G(r)=x(r,0)$ and $J(r)=\partial_\epsilon x(r,0)$. By Lemma~\ref{lem:exp}, $x$ and $\partial_rx$ are $C^1$ in $(r,\epsilon)$, so $\partial_rJ=\partial_\epsilon\partial_rx$, and
\[
J(0)=0,\qquad\partial_rJ(0)=D\,U^\sharp,\qquad J(1)=\dd F_Y(U).
\]
Write the geodesic equation as $\partial_rx(r,\epsilon)=D(Y+\epsilon U)^\sharp+\int_0^rf(r',\epsilon)\,\dd r'$ with $f^i=-\Gamma^i_{jk}(x)\partial_rx^j\partial_rx^k$. The function $f$ is $C^1$ in $(r,\epsilon)$, because $\Gamma$, $x$ and $\partial_rx$ are. Differentiating under the integral with respect to $\epsilon$ shows that $\partial_rJ=\partial_\epsilon\partial_rx$ is $C^1$ in $r$, so $J$ is of class $C^2$ in $r$, and that at $\epsilon=0$, in the coordinates $(\tau,x)$,
\[
\ddot J^i=\partial_\epsilon f^i=-\partial_l\Gamma^i_{jk}\,J^l\dot G^j\dot G^k-2\Gamma^i_{jk}\,\dot G^j\dot J^k .
\]
With $\nabla_rJ^i=\dot J^i+\Gamma^i_{jk}\dot G^jJ^k$, which is $C^1$ in $r$, and the geodesic equation for $G$, a direct computation turns this into the Jacobi equation $\nabla_r\nabla_rJ=R(\dot G,J)\dot G$; the computation is an algebraic identity in $\Gamma$ and its first derivatives, so it is valid for $C^1$ Christoffel symbols.

Let $\bar e_a(r)$ be the parallel transport of $e_a$ along $G$, and let $E_a(r)=\sum_b(\Lambda_v)^b{}_a\,\bar e_b(r)$. Both are parallel orthonormal frames along $G$, since $\Lambda_v$ preserves $\eta$. From $|\dot G|\le2|V|\le1/C_\Gamma$ and the equation $\dot{\bar e}=-\Gamma(\dot G,\bar e)$ of parallel transport we get $|\bar e_a(r)|\le e^{1}|e_a|\le3C_0$. The \emph{unboosted} frame $\bar e_a$ is thus bounded in the coordinates, while the boosted frame $E_a$ is not. By the definition of $Y^\sharp$,
\[
\dot G(0)=D\sum_aY^aE_a(0),\qquad\text{hence}\qquad\dot G(r)=D\sum_aY^aE_a(r)
\]
for all $r$, as both sides are parallel. In the same way $\nabla_rJ(0)=\partial_rJ(0)=D\sum_aU^aE_a(0)$, so $j^a(0)=0$ and $(j^a)'(0)=DU^a$. Write $J=\sum_aj^aE_a$ for the components of $J$ in this frame. Taking the inner product of the Jacobi equation with $E_a$ gives
\[
(j^a)''=\sum_b\mathcal C^a{}_b\,j^b,\qquad\mathcal C^a{}_b(r)=\eta^{aa}D^2\sum_{c,d}Y^cY^d\,\Riem\bigl(E_c,E_b,E_d,E_a\bigr)\big|_{G(r)} .
\]
For each $r$ let $\rho_r$ be the $4$-linear form on $\R^{1+n}$ with
\[
\rho_r(u_1,u_2,u_3,u_4)=\Riem\Bigl(\sum_iu_1^i\,\bar e_i(r),\ \sum_iu_2^i\,\bar e_i(r),\ \sum_iu_3^i\,\bar e_i(r),\ \sum_iu_4^i\,\bar e_i(r)\Bigr).
\]
It has the antisymmetries of Lemma~\ref{lem:boost}, and it satisfies the bound there with $\rho_0=81\,C_RC_0^4(n+1)^2$, because $|\sum_iu^i\bar e_i(r)|\le3C_0\sqrt{n+1}\,|u|$. Moreover
\[
\Riem(E_c,E_b,E_d,E_a)=\rho_r(\Lambda_v\epsilon_c,\Lambda_v\epsilon_b,\Lambda_v\epsilon_d,\Lambda_v\epsilon_a),
\]
where $\epsilon_0,\dots,\epsilon_n$ is the standard basis. By Lemma~\ref{lem:boost},
\[
\bigl|\Riem(E_c,E_b,E_d,E_a)\bigr|\le4(n+1)^2\rho_0\,\gamma^2 .
\]
Since $D^2\gamma^2=H^2$ and $|Y|<10$, the matrix $\mathcal C(r)$ has norm at most $C_2H^2$ for a constant $C_2$. Now
\[
j^a(r)=rDU^a+\int_0^r(r-r')\sum_b\mathcal C^a{}_b(r')j^b(r')\,\dd r' ,
\]
so the vector $\vec\jmath=(j^a)$ satisfies $\sup|\vec\jmath|\le D|U|+\tfrac12C_2H^2\sup|\vec\jmath|$. Decreasing $H_0$ so that $C_2H_0^2\le1$, we get $\sup|\vec\jmath|\le2D|U|$ and
\[
\bigl|\vec\jmath(1)-DU\bigr|\le C_2H^2D|U| .
\]
Finally, let $U,\tilde U\in\R^{1+n}$, with Jacobi fields $J,\tilde J$ and component vectors $\vec\jmath,\vec{\tilde\jmath}$. The frame $E_a(1)$ being orthonormal,
\[
k(Y)(U,\tilde U)=D^{-2}\,\gh\bigl(J(1),\tilde J(1)\bigr)=D^{-2}\,\eta\bigl(\vec\jmath(1),\vec{\tilde\jmath}(1)\bigr),
\]
which differs from $\eta(U,\tilde U)$ by at most $(2C_2H^2+C_2^2H^4)|U||\tilde U|\le3C_2H^2|U||\tilde U|$.
\end{proof}

The script \texttt{anc/check\_boost.py} tests (b) and (c) numerically for a metric $-\dd\tau^2+e^{2\phi}\dd x^2+e^{2\psi}\dd y^2$ with $\phi,\psi$ depending on $(\tau,x,y)$: at eight sample points with $|Y|\le2.5$, for $\gamma$ between $1$ and $10^4$ and $H\in\{0.04,0.02,0.01\}$, the largest entry of $k-\eta$ and the remainder $|\tau(F(Y))-\tau(A)-H(t+vX_1)|$, each divided by $H^2$, stay below $2$, while $\gamma^2$ reaches $10^8$.

\section{Time separation and volume in the model}\label{sec:model}

\subsection{Pairs}

A \emph{pair} is a pair of points $(A,P)$ with $A\in\cP_3\cap\{\tau>0\}$ and $A\ll P$ such that every timelike path in $M$ from $A$ to $P$ lies in $\cP_2$. By Lemma~\ref{lem:log} the vector $W_P=\log_AP$ is timelike and future directed. Let
\[
D_P=\sqrt{-\gh_A(W_P,W_P)}>0 ,
\]
and choose an adapted frame at $A$ such that the spatial part of $W_P$ is a non-negative multiple of $e_1$. Then there is a unique $v_P\in[0,1)$ with
\[
W_P=D_P\gamma_P\,(e_0+v_Pe_1),\qquad\gamma_P=(1-v_P^2)^{-1/2},
\]
and we put $H_P=D_P\gamma_P=\dd\tau(W_P)$.
If $H_P\le H_0$, Proposition~\ref{prop:rest} with this frame, $v=v_P$ and $D=D_P$ gives a chart $F_P:\BB\to\cP$ and forms $k_P$ on $\BB$. In this chart
\[
F_P(0)=A,\qquad F_P\bigl((1,0)\bigr)=\exp_A(W_P)=P ,
\]
so $F_P$ is a normal chart of $\gh$ at $A$ in the rest frame of the two points, scaled by their $\gh$-separation $D_P$. Let $\BB^+=\{Y\in\BB:\tau(F_P(Y))>0\}$, so that $F_P(\BB^+)\subset\cP^+\subset M$, and define
\[
U_P=\beta(y)\,D_P\,H_P^m,\qquad f_P=\frac{\Omega\circ F_P}{\beta(y)\,H_P^m}\quad\text{on }\BB^+ .
\]
Then, as $g=\Omega^2\gh$ and $F_P^*\gh=D_P^2k_P$,
\begin{equation}\label{eq:pull}
F_P^*g=U_P^2\,f_P^2\,k_P\qquad\text{on }\BB^+ .
\end{equation}
For $\delta>0$ we call the pair \emph{$\delta$-small} if $|A-o|<\delta$, $H_P<\delta$ and $\tau(A)\le\delta H_P$. We always take $\delta\le H_0$ and $C_1\delta^2\le1/8$, so that Lemma~\ref{lem:cone} applies to $k_P$ with $e=C_1H_P^2$ and $L=L_e\le6/5$. A piecewise $C^1$ path in $\BB$ is called \emph{upward} if its one-sided tangents are $k_P$-timelike with positive $t$-component. Let $\cK=[0,1]\times\overline B_1\subset\BB$.

\begin{lemma}\label{lem:paths}
Let $(A,P)$ be a $\delta$-small pair.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item If $\Pi$ is an upward path in $\BB$ that starts at $0$, then $F_P\circ\Pi$ is a timelike path in $M$; in particular $\Pi$ lies in $\BB^+$.
\item Every timelike path in $M$ from $A$ to $P$ is of the form $F_P\circ\Pi$, where $\Pi$ is an upward path in $\cK$ from $0$ to $(1,0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The sign of $\gh(\dd F_P(\partial_t),\partial_\tau)$ is a continuous function on $\BB$ without zeros, because $\partial_t$ is $k_P$-timelike, and at $Y=0$ the vector $\dd F_P(\partial_t)=W_P$ is future directed. So $\dd F_P$ maps the $k_P$-timelike vectors with positive $t$-component to future-directed timelike vectors of $\gh$, at every point of $\BB$.

(a) By the above, $F_P\circ\Pi$ is a future-directed timelike curve of $(\cP,\gh)$ that starts at $A$. Along it $\tau$ increases from $\tau(A)>0$. So it lies in $\cP^+\subset M$ and is a timelike path in $M$.

(b) Let $c$ be a timelike path in $M$ from $A$ to $P$. It lies in $\cP_2$, so Lemma~\ref{lem:homotopy} gives a continuous family $(c_a)_{0\le a\le1}$ of timelike paths in $M$ from $A$ to $P$, lying in $\cP$, with $c_0=c$ and $c_1(t)=\exp_A(tW_P)=F_P((t,0))$. Let $\mathcal J$ be the set of $a$ with $c_a([0,1])\subset F_P(\BB)$. It contains $1$ and it is open, as $F_P(\BB)$ is open. For $a\in\mathcal J$ the path $\Pi_a=F_P^{-1}\circ c_a$ runs from $0$ to $(1,0)$, and it is upward by the first paragraph. By Lemma~\ref{lem:cone}(a), $t$ increases along $\Pi_a$ from $0$ to $1$ and $|X|\le L\min(t,1-t)\le3/5$. So $\Pi_a$ lies in $\cK$. As $F_P(\cK)$ is compact, $\mathcal J$ is closed. Hence $0\in\mathcal J$.
\end{proof}

\begin{lemma}[The conformal factor]\label{lem:weight}
For every $\varepsilon>0$ there is $\delta>0$ such that for every $\delta$-small pair $(A,P)$ and all $Y=(t,X)\in\BB^+$ with $|Y|\le3$,
\[
\bigl|f_P(Y)-(t+v_PX_1)_+^m\bigr|\le\varepsilon ,
\]
where $u_+=\max(u,0)$.
\end{lemma}

\begin{proof}
Let $(\tau,x)=F_P(Y)$ and $\zeta=\tau/H_P>0$. By Proposition~\ref{prop:rest}(b), $|\zeta-\tau(A)/H_P-(t+v_PX_1)|\le C_1H_P$, so $|\zeta-(t+v_PX_1)|\le(1+C_1)\delta$, and since $\zeta>0$ also $|\zeta-(t+v_PX_1)_+|\le(1+C_1)\delta$. As $|t+v_PX_1|\le6$ we have $\zeta\le7$ as soon as $(1+C_1)\delta\le1$. By (iii) of Definition~\ref{def:class}, $\Omega(\tau,x)=\tau^m(\beta(x)+\vartheta(\tau,x))$ with $\sup_{x\in\overline O}|\vartheta(\tau,x)|\to0$ as $\tau\to0$. Hence
\[
f_P(Y)=\zeta^m\,\frac{\beta(x)+\vartheta(\tau,x)}{\beta(y)},\qquad\tau\le7\delta,\qquad|x-y|\le|F_P(Y)-A|+|A-o|\le(C_1+1)\delta .
\]
Since $\beta$ is continuous and positive at $y$ and $s\mapsto s^m$ is uniformly continuous on $[0,7]$, the claim follows.
\end{proof}

Only absolute errors are used here: near the points where $t+v_PX_1=0$ the function $f_P$ is small, and no relative control is needed.

\subsection{Time separation}

\begin{proposition}\label{prop:time}
For every $\varepsilon>0$ there is $\delta>0$ such that for every $\delta$-small pair $(A,P)$
\[
\frac1{m+1}-\varepsilon\ \le\ \frac{T(A,P)}{U_P}\ \le\ \frac1{\sqrt b}+\varepsilon .
\]
\end{proposition}

\begin{proof}
Let $e=C_1H_P^2\le C_1\delta^2$ and $L=L_e$, and let $\varepsilon_1=\varepsilon_1(\delta)$ be the supremum of $|f_P(Y)-(t+v_PX_1)_+^m|$ over all $\delta$-small pairs and all $Y\in\BB^+$ with $|Y|\le3$. By Lemma~\ref{lem:weight}, $\varepsilon_1(\delta)\to0$ as $\delta\to0$, and so do $C_1\delta^2$ and $L_{C_1\delta^2}-1$, which bound $e$ and $L-1$. By \eqref{eq:pull} the $g$-length of $F_P\circ\Pi$, for an upward path $\Pi$ in $\cK$ parametrised by $t$, is $U_P\int f_P\sqrt{-k_P(\Pi',\Pi')}\,\dd t$.

\emph{Lower bound.} The path $\Pi(t)=(t,0)$, $0\le t\le1$, is upward, so $F_P\circ\Pi$ is a timelike path in $M$ from $A$ to $P$ by Lemma~\ref{lem:paths}(a). On it $f_P\ge t^m-\varepsilon_1$ and $-k_P(\partial_t,\partial_t)\ge1-e$. So $T(A,P)/U_P\ge\sqrt{1-e}\,\bigl(1/(m+1)-\varepsilon_1\bigr)$.

\emph{Upper bound.} By Lemma~\ref{lem:paths}(b) every timelike path in $M$ from $A$ to $P$ is $F_P\circ\Pi$ with $\Pi(t)=(t,X(t))$, $0\le t\le1$, $X(0)=X(1)=0$, $|X|\le1$ and, by \eqref{eq:cone}, $-k_P(\Pi',\Pi')\le(1+e)(1-|X'|^2/L^2)$. Let
\[
x=X_1/L,\qquad z=t+v_Px .
\]
Then $|x'|\le|X'|/L<1$, so $z'=1+v_Px'>0$, and $z(0)=0$, $z(1)=1$. Since $|(t+v_PX_1)-z|\le L-1$ and $z\ge0$, Lemma~\ref{lem:weight} gives $f_P(\Pi(t))\le z^m+\varepsilon_2$, where $\varepsilon_2\to0$ as $\delta\to0$. Moreover $1-|X'|^2/L^2\le1-x'^2\le1-v_P^2x'^2$. Therefore the length of the path divided by $U_P$ is at most
\[
\sqrt{1+e}\,\Bigl(\int_0^1z^m\sqrt{(1+v_Px')(1-v_Px')}\;\dd t+\varepsilon_2\Bigr),
\]
and by the Cauchy--Schwarz inequality
\[
\int_0^1z^m\sqrt{(1+v_Px')(1-v_Px')}\;\dd t\le\Bigl(\int_0^1z^{2m}z'\,\dd t\Bigr)^{\!1/2}\Bigl(\int_0^1(1-v_Px')\,\dd t\Bigr)^{\!1/2}=\Bigl(\frac1b\Bigr)^{\!1/2}\cdot1 ,
\]
because $\int_0^1z^{2m}z'\,\dd t=z^{2m+1}/(2m+1)\big|_0^1$ and $x(0)=x(1)=0$. The bound does not depend on the path, so it holds for the supremum.
\end{proof}

The upper bound holds for every velocity $v_P$. It is not sharp for small $v_P$: in the flat model with $v_P=0$ the supremum is $1/(m+1)$, attained by the straight path, and $1/(m+1)<1/\sqrt b$ because $(m+1)^2>2m+1$.

\subsection{Volume}

Let $\cD=\cD_1(0,(1,0))=\{(t,X):|X|<\min(t,1-t)\}$ be the unit diamond.

\begin{lemma}\label{lem:integral}
$\displaystyle\int_{\cD}(t+X_1)^{2m\nu}\,\dd t\,\dd X=c_n\,\frac{\Be(b\nu,\nu)}{\Be(\nu,\nu)}=c_n\,\ell\,b^{-\nu}$.
\end{lemma}

\begin{proof}
Write $X=(X_1,X')$ with $X'\in\R^{n-1}$ and use the coordinates $z=t+X_1$, $l=t-X_1$, in which $\dd t\,\dd X_1=\tfrac12\dd z\,\dd l$. The condition $|X|<t$ reads $|X'|^2<zl$ with $z,l>0$, and $|X|<1-t$ reads $|X'|^2<(1-z)(1-l)$ with $z,l<1$. So for $z,l\in(0,1)$ the slice of $\cD$ is a ball of dimension $n-1$ and squared radius $\min(zl,(1-z)(1-l))$, of measure $\omega_{n-1}\min(zl,(1-z)(1-l))^{\nu-1}$, as $(n-1)/2=\nu-1$. Now $zl<(1-z)(1-l)$ if and only if $l<1-z$, and
\[
\int_0^{1-z}(zl)^{\nu-1}\dd l+\int_{1-z}^1\bigl((1-z)(1-l)\bigr)^{\nu-1}\dd l=\frac{z^{\nu-1}(1-z)^\nu+(1-z)^{\nu-1}z^\nu}{\nu}=\frac{[z(1-z)]^{\nu-1}}{\nu} .
\]
Hence, for every $\mu\ge0$,
\[
\int_{\cD}(t+X_1)^{\mu}\,\dd t\,\dd X=\frac{\omega_{n-1}}{2\nu}\int_0^1z^{\mu+\nu-1}(1-z)^{\nu-1}\dd z=\frac{\omega_{n-1}}{2\nu}\,\Be(\mu+\nu,\nu).
\]
For $\mu=0$ the left side is $c_n$ by Lemma~\ref{lem:diamond}, so $\omega_{n-1}/(2\nu)=c_n/\Be(\nu,\nu)$. For $\mu=2m\nu$ we have $\mu+\nu=b\nu$.
\end{proof}

\begin{lemma}\label{lem:ell}
If $n\ge2$ and $m>0$, then $\ell=b^\nu\Be(b\nu,\nu)/\Be(\nu,\nu)>1$. If $n=1$ or $m=0$, then $\ell=1$.
\end{lemma}

\begin{proof}
The substitution $z=s^{1/b}$ in $\Be(b\nu,\nu)=\int_0^1z^{b\nu-1}(1-z)^{\nu-1}\dd z$ gives
\[
b^\nu\,\Be(b\nu,\nu)=\int_0^1s^{\nu-1}\bigl[b\,(1-s^{1/b})\bigr]^{\nu-1}\dd s .
\]
If $m=0$ then $b=1$, and if $n=1$ then $\nu=1$; in both cases the right side equals $\Be(\nu,\nu)$. Let $b>1$ and $\nu>1$. The function $s\mapsto s^{1/b}$ is strictly concave, so it lies below its tangent at $s=1$: $s^{1/b}<1+(s-1)/b$ for $0<s<1$. Hence $b(1-s^{1/b})>1-s$, and the right side is larger than $\int_0^1s^{\nu-1}(1-s)^{\nu-1}\dd s=\Be(\nu,\nu)$.
\end{proof}

This is \cite[Lemma~5.3]{P1}. For $n=3$, $\ell=3b/(2b+1)$.

\begin{proposition}\label{prop:vol}
Let $0<w<1$. For every $\varepsilon>0$ there is $\delta>0$ such that for every $\delta$-small pair $(A,P)$ with $v_P\ge w$
\[
\frac{V(A,P)}{U_P^{\,n+1}}\ \ge\ c_n\bigl(w^{2m\nu}\,\ell\,b^{-\nu}-\varepsilon\bigr).
\]
\end{proposition}

\begin{proof}
Let $e$, $L$ and $\varepsilon_1$ be as in the proof of Proposition~\ref{prop:time}, and let $\cD'=\cD_{1/L}(0,(1,0))\subset\cD$. For $Y\in\cD'$ the two straight segments from $0$ to $Y$ and from $Y$ to $(1,0)$ have velocities of norm less than $1/L$ and lie in $\cK$. They form an upward path by Lemma~\ref{lem:cone}(a), and by Lemma~\ref{lem:paths}(a) its image is a timelike path in $M$ from $A$ to $P$ through $F_P(Y)$. So $F_P(\cD')\subset I(A,P)$, and by \eqref{eq:pull} and Lemma~\ref{lem:cone}(b)
\[
\frac{V(A,P)}{U_P^{\,n+1}}\ \ge\ \int_{\cD'}f_P^{\,n+1}\sqrt{|\det k_P|}\;\dd Y\ \ge\ (1-e)^\nu\int_{\cD'}f_P^{\,n+1}\,\dd Y .
\]
On $\cD$ we have $t+X_1\ge0$ and $t\ge0$, so for $v_P\ge w$
\[
t+v_PX_1=w(t+X_1)+(v_P-w)(t+X_1)+(1-v_P)\,t\ \ge\ w\,(t+X_1)\ \ge0 .
\]
By Lemma~\ref{lem:weight}, $f_P\ge(t+v_PX_1)^m-\varepsilon_1$ on $\cD'$, and since $0\le t+v_PX_1\le2$,
\[
f_P^{\,n+1}\ \ge\ (t+v_PX_1)^{m(n+1)}-(n+1)2^{mn}\varepsilon_1\ \ge\ w^{2m\nu}(t+X_1)^{2m\nu}-(n+1)2^{mn}\varepsilon_1 .
\]
The measure of $\cD\setminus\cD'$ is $c_n(1-L^{-n})$ by Lemma~\ref{lem:diamond}, and $(t+X_1)^{2m\nu}\le2^{2m\nu}$. With Lemma~\ref{lem:integral} we get
\[
\int_{\cD'}f_P^{\,n+1}\,\dd Y\ \ge\ w^{2m\nu}c_n\,\ell\,b^{-\nu}-2^{2m\nu}c_n(1-L^{-n})-(n+1)2^{mn}\varepsilon_1c_n ,
\]
and the last two terms and $e$ tend to $0$ as $\delta\to0$.
\end{proof}

For $v_P$ near $0$ no lower bound of this strength holds: for $n=3$ and $m=9$ the ratio $V/(c_nT^{n+1})$ of the comoving pairs tends to a number below $1$ (Section~\ref{sec:limits}). This is why the pair has to be chosen.

\section{Proof of Theorem \ref{thm:main}}\label{sec:proof}

Let $n\ge2$. We continue with the extension, the boundary point $\tilde p$, the curve $\sigma$ and the chart of Sections~\ref{sec:end} to~\ref{sec:chart}, and derive a contradiction.

\emph{Constants.} By Lemma~\ref{lem:ell}, $\ell>1$. Put
\[
w=\ell^{-1/(4m\nu)}\in(0,1),\qquad u=\tfrac14,\qquad\alpha=u\sqrt{1-w^2},
\]
so that $w^{2m\nu}\ell=\sqrt\ell$. Fix $\varepsilon\in(0,1/(2(m+1))]$ so small that
\begin{equation}\label{eq:eps}
\frac{w^{2m\nu}\,\ell\,b^{-\nu}-\varepsilon}{(b^{-1/2}+\varepsilon)^{n+1}}\ \ge\ \frac{1+\sqrt\ell}{2} ;
\end{equation}
this is possible because the left side tends to $w^{2m\nu}\ell=\sqrt\ell$ as $\varepsilon\to0$. Let $\delta_0>0$ be such that $\delta_0\le H_0$, $C_1\delta_0^2\le1/8$, $L_e<1/w$ for $e=C_1\delta_0^2$, and Propositions~\ref{prop:time} and~\ref{prop:vol}, the latter with this $w$, hold with this $\varepsilon$ for all $\delta_0$-small pairs. Put $\delta=\delta_0/4$, so that a $4\delta$-small pair is a $\delta_0$-small pair.

\emph{Step 1: the pair on the curve.} For $0<S<\min(S_1,1)$ choose $s=s(S)\in(0,S/2]$ with $\tau(\sigma(s))\le S\,\tau(\sigma(S))$; this is possible because $\tau(\sigma(s))\to0$ as $s\to0$ (Lemma~\ref{lem:limit}). Let $A=\sigma(s)$ and $Q=\sigma(S)$. We claim that $(A,Q)$ is a $\delta$-small pair when $S$ is small enough. Indeed $A\ll Q$ along $\sigma$, the product coordinates of $A$ and $Q$ tend to $o$ as $S\to0$ by Lemma~\ref{lem:limit}, so $A\in\cP_3$, and all timelike paths in $M$ from $A$ to $Q$ lie in $\cP_2$ by Lemma~\ref{lem:local}. Since $\log$ is continuous and $\log_oo=0$, $H_Q\le|\log_AQ|\to0$. Finally, Proposition~\ref{prop:rest}(b) at $Y=(1,0)$ gives $|\tau(Q)-\tau(A)-H_Q|\le C_1H_Q^2$, hence $H_Q(1+C_1H_Q)\ge\tau(Q)-\tau(A)\ge(1-S)\tau(Q)$ and
\[
\frac{\tau(A)}{H_Q}\le\frac{S\,(1+C_1H_Q)}{1-S}\longrightarrow0 .
\]

\emph{Step 2: the second upper end point.} Write $v=v_Q$ and let
\[
Y_q=(u,\,uw,\,0,\dots,0)\in\cK,\qquad q=F_Q(Y_q).
\]
The straight segments from $0$ to $Y_q$ and from $Y_q$ to $(1,0)$ have velocities of norm $w$ and $uw/(1-u)=w/3$, both less than $1/L_e$. So they form an upward path in $\cK$, and by Lemma~\ref{lem:paths}(a) its image is a timelike path in $M$ from $A$ through $q$ to $Q$. Hence $q\in I(A,Q)$, every timelike path in $M$ from $A$ to $q$ lies in $\cP_2$ (Lemma~\ref{lem:local}), and $(A,q)$ is a pair. We compute its data. By the definition of $F_Q$, $\log_Aq=D_Q\,Y_q^\sharp$. Now $Y_q=\alpha\,\Lambda_w(1,0)$, because $\alpha(1-w^2)^{-1/2}=u$, and $\Lambda_v\Lambda_w=\Lambda_{v'}$ with $v'=(v+w)/(1+vw)$. So
\[
\log_Aq=\alpha D_Q\,\gamma'\,(e_0+v'e_1),\qquad\gamma'=(1-v'^2)^{-1/2}=\gamma_Q\,(1-w^2)^{-1/2}(1+vw).
\]
Therefore the pair $(A,q)$ has the same adapted frame as $(A,Q)$ and
\begin{equation}\label{eq:qdata}
D_q=\alpha D_Q,\qquad v_q=\frac{v+w}{1+vw}\ \ge\ w,\qquad H_q=D_q\gamma'=u\,(1+vw)\,H_Q\in\bigl[\tfrac14H_Q,\tfrac12H_Q\bigr].
\end{equation}
The inequality $v_q\ge w$ holds because $v'-w=v(1-w^2)/(1+vw)\ge0$. It holds whatever the value of $v=v_Q$ is; this is the reason for choosing $q$ in the rest frame of $(A,Q)$. By \eqref{eq:qdata}, $H_q<\delta$ and $\tau(A)\le\delta H_Q\le4\delta H_q$, so $(A,q)$ is a $4\delta$-small pair with $v_q\ge w$.

\emph{Step 3: the time separation of $(A,q)$ is comparable to $S$.} By Proposition~\ref{prop:time} for the two pairs and by $\varepsilon\le1/(2(m+1))$,
\[
T(A,q)\ge\frac{U_q}{2(m+1)},\qquad T(A,Q)\le\bigl(b^{-1/2}+\varepsilon\bigr)U_Q\le2U_Q,
\]
and by \eqref{eq:qdata} $U_q/U_Q=(D_q/D_Q)(H_q/H_Q)^m\ge\alpha u^m$. With $T(A,Q)\ge S/3$ from Proposition~\ref{prop:flat} this gives
\[
T(A,q)\ \ge\ C\,S,\qquad C=\frac{\alpha\,u^m}{12\,(m+1)} .
\]

\emph{Step 4: the contradiction.} By Propositions~\ref{prop:time} and~\ref{prop:vol} for the pair $(A,q)$ and by \eqref{eq:eps},
\[
\frac{V(A,q)}{c_n\,T(A,q)^{n+1}}\ \ge\ \frac{w^{2m\nu}\,\ell\,b^{-\nu}-\varepsilon}{(b^{-1/2}+\varepsilon)^{n+1}}\ \ge\ \frac{1+\sqrt\ell}{2} .
\]
On the other hand, by Proposition~\ref{prop:flat} with the constant $C$ of Step~3 and with $(\sqrt\ell-1)/4$ in place of $\varepsilon$, for all sufficiently small $S$
\[
\frac{V(A,q)}{c_n\,T(A,q)^{n+1}}\ \le\ 1+\frac{\sqrt\ell-1}{4}\ <\ \frac{1+\sqrt\ell}{2} .
\]
This contradiction shows that $\partial^-\iota(M)$ is empty, and proves Theorem~\ref{thm:main}. \qed

\section{The corollaries, the excluded cases, and limits}\label{sec:limits}

\subsection*{Proof of Corollary \ref{cor:warped}}

Since $a(t)\ge\tfrac12a_0t^p$ for small $t$ and $p<1$, the conformal time $\tau(t)=\int_0^t\dd u/a(u)$ is finite. It is a $C^3$ diffeomorphism from $(0,t_1)$ onto an interval $(0,\tau_1)$, and with $\Omega(\tau)=a(t(\tau))$, a positive $C^2$ function,
\[
-\dd t^2+a(t)^2h=\Omega(\tau)^2\bigl(-\dd\tau^2+h\bigr).
\]
From $a(u)=a_0u^p(1+o(1))$ we get $\tau(t)=t^{1-p}(1+o(1))/(a_0(1-p))$ as $t\to0$, hence $t=[a_0(1-p)\tau]^{1/(1-p)}(1+o(1))$ and
\[
\Omega(\tau)=a_0\,t^p(1+o(1))=a_0\,[a_0(1-p)]^{m}\,\tau^{m}\,(1+o(1)),\qquad m=\frac p{1-p}>0 .
\]
So $N$, $h_\tau=h$ and $\Omega$ form a conformally regular power-law big bang, with $\lambda=1$ and constant $\beta$. Let $M_t$ and $M_\tau$ be the two spacetimes. The map $\Phi(t,x)=(\tau(t),x)$ is an isometry of $M_t$ onto $M_\tau$ that preserves the time orientation, and it is a $C^3$ diffeomorphism. If $\iota$ is a $C^0$-extension of $M_t$ with a past boundary point, then $\iota\circ\Phi^{-1}$ is a $C^1$ isometric embedding of $M_\tau$ with the same image and the same past boundary. This contradicts Theorem~\ref{thm:main} in the form of Remark~\ref{rem:c1}. \qed

\subsection*{Proof of Corollary \ref{cor:homog}}

The elements of the group are isometries of $h_0$, so they preserve the distance $d_0$. Fix $x_0\in N$ and $\rho>0$ such that the closed $d_0$-ball of radius $\rho$ about $x_0$ is compact; this is possible because $N$ is locally compact and $d_0$ induces its topology. By transitivity every closed $d_0$-ball of radius $\rho$ is compact. A Cauchy sequence for $d_0$ is eventually contained in one such ball, so it converges. Thus $h_0$ is complete. Let $\tau_2\in(0,\tau_1)$. The function $(\tau,\xi)\mapsto h_\tau(\xi,\xi)$ is continuous and positive on the compact set of all $(\tau,\xi)$ with $0\le\tau\le\tau_2$, $\xi$ tangent to $N$ at $x_0$ and $h_0(\xi,\xi)=1$. Let $\lambda^2>0$ be its minimum, so that $h_\tau\ge\lambda^2h_0$ at $x_0$ for $\tau\le\tau_2$. If $x=\phi(x_0)$ with $\phi$ in the group and $\xi$ is tangent to $N$ at $x$, then, with $\xi_0=(\dd\phi)^{-1}\xi$,
\[
h_\tau(\xi,\xi)=h_\tau(\xi_0,\xi_0)\ge\lambda^2h_0(\xi_0,\xi_0)=\lambda^2h_0(\xi,\xi).
\]
So (ii) holds, and Theorem~\ref{thm:main} applies. \qed

\subsection*{Proof of Corollary \ref{cor:gauge}}

Let $\operatorname{grad}Z$ be the gradient of $Z$ with respect to $G$. On the open set where $\dd Z$ is timelike, which contains $N$, put
\[
V=\bigl(-G(\operatorname{grad}Z,\operatorname{grad}Z)\bigr)^{1/2}>0,\qquad Y=-V^{-2}\operatorname{grad}Z .
\]
Then $Y$ is a smooth vector field with $\dd Z(Y)=1$ and $G(Y,Y)=-V^{-2}$, and $G(Y,\xi)=0$ for every $\xi$ tangent to a level set of $Z$. The set $N$ is a compact hypersurface, because $\dd Z\neq0$ on it. So there is $\epsilon>0$ such that the integral curve $\tau\mapsto\Psi(\tau,x)$ of $Y$ with $\Psi(0,x)=x$ is defined for all $x\in N$ and $|\tau|<\epsilon$. We have $Z(\Psi(\tau,x))=\tau$. The map $\Psi:(-\epsilon,\epsilon)\times N\to\mathcal M$ is smooth, and its differential is invertible along $\{0\}\times N$, hence, after decreasing $\epsilon$, everywhere. It is injective: if $\Psi(\tau,x)=\Psi(\tau',x')$ then $\tau=\tau'$ by applying $Z$, and $x=x'$ by the uniqueness of integral curves. So $\Psi$ is a diffeomorphism onto an open neighbourhood $\mathcal U$ of $N$, and $\mathcal U\cap\{Z>0\}=\Psi((0,\epsilon)\times N)$. Since $\Psi$ maps $\{\tau\}\times N$ into a level set of $Z$ and $\partial_\tau$ to $Y$,
\[
\Psi^*G=-V^{-2}\dd\tau^2+k_\tau ,
\]
where $V$ now stands for $V\circ\Psi$ and $k_\tau$ is the pull-back of $G$ to $\{\tau\}\times N$. The level sets of $Z$ are spacelike, so $k_\tau$ is a Riemannian metric, and it depends smoothly on $(\tau,x)$. Therefore
\[
\Psi^*\bigl(Z^{2r}G\bigr)=\Omega^2\bigl(-\dd\tau^2+h_\tau\bigr),\qquad\Omega=\tau^r/V,\qquad h_\tau=V^2k_\tau .
\]
Condition (i) of Definition~\ref{def:class} holds. The metric $h_0$ on the compact manifold $N$ is complete, and the positive continuous function $(\tau,\xi)\mapsto h_\tau(\xi,\xi)$ on the compact set of all $(\tau,\xi)$ with $0\le\tau\le\epsilon/2$ and $h_0(\xi,\xi)=1$ has a positive minimum $\lambda^2$; so (ii) holds on $[0,\epsilon/2)$. Finally $\Omega/\tau^r=1/V$ converges to $\beta=1/V(0,\cdot)$ uniformly on $N$, which is (iii) with $m=r$. Replace $\epsilon$ by $\epsilon/2$ and $\mathcal U$ by $\Psi((-\epsilon/2,\epsilon/2)\times N)$. The vector field $\partial_\tau$ corresponds to $Y$, along which $Z$ increases. So $\Psi$ is an isometry from the spacetime of this conformally regular power-law big bang onto $(\mathcal U\cap\{Z>0\},Z^{2r}G)$ with the stated time orientation. \qed

\begin{remark}[One-sided version]\label{rem:boundary}
Let $\mathcal M$ be a smooth manifold with boundary, of dimension $n+1$, and let $G$ be a Lorentzian metric and $Z$ a function on $\mathcal M$, both smooth up to the boundary. Suppose that the boundary is $N=Z^{-1}(0)$, that $N$ is compact and connected, that $Z>0$ in the interior, and that $\dd Z$ is timelike at every point of $N$; and let $r>0$. Then $N$ has a neighbourhood $\mathcal U$ in $\mathcal M$ such that $(\mathcal U\setminus N,\ Z^{2r}G)$, time-oriented so that $Z$ increases to the future, is isometric to the spacetime of a conformally regular power-law big bang with exponent $r$; in particular it is past $C^0$-inextendible. The proof is the one just given: $Y$ is transverse to the boundary and points inward, its integral curves starting on $N$ are defined for $0\le\tau<\epsilon$, $\Psi$ is a diffeomorphism from $[0,\epsilon)\times N$ onto a neighbourhood of $N$ in $\mathcal M$, and \textup{(i)} holds with one-sided derivatives at $\tau=0$. This is the situation in which a singularity surface is attached to a physical spacetime as a boundary.
\end{remark}

\subsection*{Proof of Corollary \ref{cor:szekeres}}

Let $\tau=3t^{1/3}$. Then $\dd t=(\tau^2/9)\,\dd\tau$, $t^{4/3}=(\tau^2/9)^2$ and $t^{2/3}=\tau^2/9$, so
\[
g=\Bigl(\frac{\tau^2}9\Bigr)^{\!2}\Bigl(-\dd\tau^2+\dd x^2+\dd y^2+\bigl(A+k\,\tau^2/9\bigr)^2\dd z^2\Bigr)\qquad\text{on }(0,\infty)\times\R^3 .
\]
This is of the form of Definition~\ref{def:class} with $N=\R^3$, $\tau_1=\infty$, $\Omega=\tau^2/9$, $m=2$, $\beta=1/9$ and $h_\tau=\dd x^2+\dd y^2+(A+k\tau^2/9)^2\dd z^2$, which is smooth in $(\tau,x,y,z)$ for $\tau\ge0$. As $k\ge0$ and $A>0$ we have $h_\tau\ge h_0$, so $\lambda=1$. Let $c_*>0$ be a lower bound of $A$. Then $h_0\ge\min(1,c_*^2)(\dd x^2+\dd y^2+\dd z^2)$, so a Cauchy sequence for $d_0$ is a Cauchy sequence for the Euclidean distance; it converges in $\R^3$, and then also for $d_0$, which induces the same topology. So $h_0$ is complete. The map $(t,x,y,z)\mapsto(\tau,x,y,z)$ is a smooth diffeomorphism of $(0,\infty)\times\R^3$ that preserves the time orientation, and Theorem~\ref{thm:main} applies. \qed

Here $m=2$ corresponds to $p=2/3$, the exponent of dust, and $\ell_{3,2}=15/11$.

\subsection{Solutions with isotropic singularities in the literature}\label{sec:sources}

Several families of solutions of the Einstein equations with an isotropic singularity have been constructed with data given on the singularity surface. According to the sources cited below, the following ones have the form required by Corollary~\ref{cor:gauge}, with Remark~\ref{rem:boundary}, or by Corollary~\ref{cor:homog}. The list is a reading of the sources by the AI systems named in Section~\ref{sec:method}; it rests on the regularity statements of those sources, which are not proved again here, and it is not part of the theorems of this paper. Section and equation numbers are those of the arXiv versions. The sources use the signature $(+,-,-,-)$.
\begin{itemize}[leftmargin=2em,label=$\bullet$]
\item \emph{Perfect fluids with pressure $(\gamma-1)\rho$, $1<\gamma<2$} \cite[Section~4]{AT1}. The physical metric is $Z^{2r}$ times a metric of the form $V^{-2}\dd Z^2+h_{ij}\dd x^i\dd x^j$ with negative definite $h_{ij}$ \cite[(38)]{AT1}, where $r=2/(3\gamma-2)$ and $V=1$ on the singularity surface, and for smooth data the solution is smooth up to $Z=0$ \cite[Section~4.4]{AT1}. For such a solution on $[0,Z_0)\times N$ with $N$ compact and connected this is the form of Definition~\ref{def:class} with $\tau=Z$, $\Omega=Z^r/V$, $h_\tau=-V^2h$, $m=r$ and $\beta=1$. This includes radiation, $\gamma=4/3$, $m=1$.
\item \emph{Stiff fluids, $\gamma=2$} \cite[Section~5]{AT1}, with $m=1/2$: Corollary~\ref{cor:gauge} applies to a smooth solution along a compact singularity surface.
\item \emph{Spatially homogeneous dust, $\gamma=1$} \cite[Section~6]{AT1}: there $\tau=Z=(3t)^{1/3}$, $\Omega=\tau^2$, $m=2$, and $h_\tau$ is a left-invariant metric on a three-dimensional Lie group. Corollary~\ref{cor:homog} applies.
\item \emph{Radiation fluids with a positive cosmological constant} \cite[Sections~3.1--3.3]{Tod07}: the FLRW, Kantowski--Sachs, Bianchi~III and diagonal Bianchi class~A solutions considered there have $m=1$ and homogeneous slices, and Corollary~\ref{cor:homog} applies where \textup{(i)} holds. The FLRW cases are already covered by \cite{P1} and Corollary~\ref{cor:warped}. For the diagonal class~A solutions the regularity \textup{(i)} at $\tau=0$ is not stated in the source in this form; it was inferred from the evolution equations given there by the first of the AI systems named in Section~\ref{sec:method} and has not been rechecked, so this case is listed as inferred.
\item \emph{Massless collisionless matter}: the Bianchi solutions of the Einstein--Vlasov system of \cite[Section~6]{AT2}, with $m=1$ and Corollary~\ref{cor:homog}, and the inhomogeneous solutions of \cite{An3} along a compact singularity surface, with $m=1$ and Corollary~\ref{cor:gauge}.
\end{itemize}
In each case the conclusion is that the spacetime in question, on the time interval on which its conformal metric is regular in the sense of (i) (for the homogeneous cases) or on a collar $0<Z<\epsilon$ of the singularity surface (for the others), has no continuous extension with a past boundary point. No statement is made about solutions with non-compact, non-homogeneous singularity surfaces: there the local existence times need not have a positive lower bound, and (ii) has to be checked case by case. The original paper \cite{GW85} was not available to us in full text; what is said here about its definition follows \cite{AT1} and \cite{ES}. The list is not claimed to be complete.

\subsection*{The two excluded cases}

\emph{$m=0$.} If \textup{(iii)} holds with $m=0$, then $\Omega$ extends continuously to $\tau=0$ with $\Omega(0,x)=\beta(x)>0$. The metric $\Omega(|\tau|,x)^2\bigl(-\dd\tau^2+h_{|\tau|}\bigr)$ on $(-\tau_1,\tau_1)\times N$ is then a continuous Lorentzian metric that equals $g$ for $\tau>0$. So the inclusion of $M$ is a $C^0$-extension, and for $x_0\in N$ and $0<c<\tau_1$ the curve $s\mapsto(cs,x_0)$, $0\le s\le1$, is timelike, starts on the boundary $\{0\}\times N$ and is future directed in $M$: the past boundary is not empty. In the proof, $b=1$ and $\ell=1$ (Lemma~\ref{lem:ell}), and no $w<1$ with $w^{2m\nu}\ell>1$ exists.

\emph{$n=1$.} Let $N=\R$, $h_\tau=\dd x^2$, $\Omega=\tau^m$ with $m>0$, and $\tau_1=\infty$. With $\Sigma=\tau^{b}/b$ and $X=x-\tau$ we have $\dd\Sigma=\tau^{2m}\dd\tau$ and
\[
g=\tau^{2m}\bigl(-\dd\tau^2+\dd x^2\bigr)=2\,\dd\Sigma\,\dd X+\phi(\Sigma)\,\dd X^2,\qquad\phi(\Sigma)=(b\Sigma)^{2m/b}\quad(\Sigma>0).
\]
Put $\phi(\Sigma)=0$ for $\Sigma\le0$. Then $\gt=2\,\dd\Sigma\,\dd X+\phi(\Sigma)\,\dd X^2$ is a continuous Lorentzian metric on $\R^2$ (its determinant is $-1$), and $(\tau,x)\mapsto(\Sigma,X)$ is a smooth isometric embedding of $M$ onto $\{\Sigma>0\}$. For small $c>0$ the curve $s\mapsto(\Sigma,X)=(cs,-cs)$, $0\le s\le1$, has tangent of squared length $c^2(-2+\phi(cs))<0$, starts on the boundary $\{\Sigma=0\}$ and is future directed in $M$, since $\tau$ increases along it. So the past boundary is not empty. This is the extension of \cite[Section~3.2]{GL}, in the form given in \cite[Section~8]{P1}. In the proof, $\nu=1$ and $\ell=1$: the strict inequality of Lemma~\ref{lem:ell} comes from the $n-1$ transverse directions of the diamond.

\subsection*{Why the pair has to be chosen}

For the comoving pairs, that is $v_P=0$, the volume ratio need not exceed $1$. Take $n=3$ and the flat model $g=\tau^{18}(-\dd\tau^2+|\dd x|^2)$, $m=9$, with upper tip $(1,0)$, in the limit in which the lower tip tends to $(0,0)$. The time separation is $\int_0^1\tau^9\dd\tau=1/10$, attained by the straight path, and the volume of the diamond is $\frac{4\pi}3\bigl(\int_0^{1/2}\tau^{39}\dd\tau+\int_{1/2}^1\tau^{36}(1-\tau)^3\dd\tau\bigr)$. With $c_3=\pi/24$ the ratio $V/(c_3T^4)$ is
\[
320000\Bigl(\int_0^{1/2}\tau^{39}\dd\tau+\int_{1/2}^1\tau^{36}(1-\tau)^3\dd\tau\Bigr)=0.8753\ldots<1 ,
\]
while $\sqrt{\ell_{3,9}}=\sqrt{19/13}>1.2$. This computation is in \cite[Section~7]{P1}; that the comoving ratio of the FLRW models drops below the Minkowski value for exponents $p$ close to $1$ was proved by Le \cite[Theorem~1.8]{Le2}. In \cite{P1} the difficulty was met in two steps: the curve cannot become lightlike in the conformal picture, and then a second end point at a fixed almost lightlike direction is used. Here both steps are replaced by the choice of $q$ in Step~2 of Section~\ref{sec:proof}. The numbers of this subsection and of Lemmas~\ref{lem:integral} and~\ref{lem:ell} are recomputed in \texttt{anc/check\_constants.py}.

\subsection*{What is not shown}

\begin{itemize}[leftmargin=2em,label=$\bullet$]
\item Nothing is said about the future boundary, or about boundary points of an extension that are not past end points of timelike curves from $M$. In particular Theorem~\ref{thm:main} does not say that these spacetimes are $C^0$-inextendible. By a lemma of Sbierski \cite[Lemma~1.8]{S23}, which we quote and have not re-derived, every $C^0$-extension has a future or a past boundary point. With Theorem~\ref{thm:main} this gives the following form of the result: every $C^0$-extension of one of these spacetimes has a boundary point that is reached by a future directed timelike curve from $M$, and none that is reached by a past directed one.
\item The curve in Definition~\ref{def:past} is differentiable up to its end point and timelike there. A boundary point reached only by timelike curves whose tangent degenerates at the end point is not excluded.
\item The limit $\beta$ in \textup{(iii)} has to be positive at every point of $N$.
\item All spatial directions contract at the same rate $\tau^m$. Metrics in which different directions scale with different powers of the time, such as the Kasner solutions, are not of the form of Definition~\ref{def:class}, and the argument does not apply to them. Isotropic singularities are special among the solutions of the Einstein equations: in \cite{AT1} the data on the singularity surface consist of its $3$-metric alone.
\item Condition (i) asks that $h_\tau$ be $C^2$ up to $\tau=0$; the proof uses the curvature of the reflected metric $\gh$ (Proposition~\ref{prop:rest}). Big bangs whose conformal metric is less regular at the singular time are not covered. An example of interest is the work of Beyer, Garfinkle, Isenberg and Oliynyk \cite{BGIO}. They prove that the spatially flat FLRW solutions of the Einstein--scalar field equations with an exponential potential, in the ekpyrotic regime, are nonlinearly stable towards the big bang, and that the perturbed solutions isotropise there. As we read the introduction of \cite{BGIO}, the conformally rescaled metric of the perturbed solutions is shown to extend continuously to the singular time, and no higher regularity is claimed. So Theorem~\ref{thm:main} does not apply to those solutions as it stands, and whether they are past $C^0$-inextendible is, as far as we know, open.
\item Condition (iii) asks for a pure power. A factor such as $\Omega=\tau\log(1/\tau)$ is not covered.
\item Condition (ii) is used to keep the timelike paths between two points in a compact set (Lemmas~\ref{lem:speed} and~\ref{lem:compact}). It holds automatically when $N$ is compact or homogeneous. We do not know whether it can be dropped when $N$ is not compact. Without it a timelike curve may run off to spatial infinity in finite time, and a boundary point reached in that way is not excluded by our argument.
\item The gap $\ell_{n,m}-1$ tends to $0$ as $m\to0$, and no statement uniform in $m$ is made.
\item Corollary~\ref{cor:gauge} is about a neighbourhood of the singularity surface, not about a maximal development that contains it.
\end{itemize}


\begin{thebibliography}{99}\setlength{\itemsep}{2pt}
\bibitem{An3} K.~Anguige, \emph{Isotropic cosmological singularities 3: The Cauchy problem for the inhomogeneous conformal Einstein--Vlasov equations}, Ann.\ Physics 282 (2000), 395--419; arXiv:gr-qc/9903018.
\bibitem{AT1} K.~Anguige and K.~P.~Tod, \emph{Isotropic cosmological singularities 1: Polytropic perfect fluid spacetimes}, Ann.\ Physics 276 (1999), 257--293; arXiv:gr-qc/9903008.
\bibitem{AT2} K.~Anguige and K.~P.~Tod, \emph{Isotropic cosmological singularities 2: The Einstein--Vlasov system}, Ann.\ Physics 276 (1999), 294--320; arXiv:gr-qc/9903009.
\bibitem{BGIO} F.~Beyer, D.~Garfinkle, J.~Isenberg and T.~A.~Oliynyk, \emph{Big bang stability and isotropisation for the Einstein-scalar field equations in the ekpyrotic regime}, arXiv:2604.00297v1 (31 March 2026).
\bibitem{BKL} \emph{Prescribed BKL oscillations in vacuum spacetimes without local symmetries}, Hexagon preprint hexagon:2612.05769v1 (22 December 2026); declared primarily AI-generated, contributed by Yi-kun Li.
\bibitem{BH} M.~R.~Bridson and A.~Haefliger, \emph{Metric spaces of non-positive curvature}, Grundlehren der mathematischen Wissenschaften 319, Springer, Berlin, 1999.
\bibitem{GL} G.~J.~Galloway and E.~Ling, \emph{Some remarks on the $C^0$-(in)extendibility of spacetimes}, Ann.\ Henri Poincar\'e 18 (2017), no.~10, 3427--3477; arXiv:1610.03008.
\bibitem{GLS} G.~J.~Galloway, E.~Ling and J.~Sbierski, \emph{Timelike completeness as an obstruction to $C^0$-extensions}, Comm.\ Math.\ Phys.\ 359 (2018), no.~3, 937--949; arXiv:1704.00353.
\bibitem{GCW} S.~W.~Goode, A.~A.~Coley and J.~Wainwright, \emph{The isotropic singularity in cosmology}, Class.\ Quantum Grav.\ 9 (1992), 445--455.
\bibitem{GW82} S.~W.~Goode and J.~Wainwright, \emph{Friedmann-like singularities in Szekeres' cosmological models}, Mon.\ Not.\ R.\ Astron.\ Soc.\ 198 (1982), 83--90.
\bibitem{GW85} S.~W.~Goode and J.~Wainwright, \emph{Isotropic singularities in cosmological models}, Class.\ Quantum Grav.\ 2 (1985), 99--115.
\bibitem{ES} G.~Ericksson and S.~M.~Scott, \emph{General properties of cosmological models with an isotropic singularity}, Gen.\ Relativity Gravitation 34 (2002), 1657; arXiv:gr-qc/0302098.
\bibitem{CL} B.-L.~Chen and P.~G.~LeFloch, \emph{Injectivity radius of Lorentzian manifolds}, arXiv:math/0612860.
\bibitem{GS} G.~W.~Gibbons and S.~N.~Solodukhin, \emph{The geometry of small causal diamonds}, Phys.\ Lett.\ B 649 (2007), 317--324; arXiv:hep-th/0703098.
\bibitem{GvB} M.~Graf and M.~van den Beld-Serrano, \emph{$C^0$-inextendibility of FLRW spacetimes within a subclass of axisymmetric spacetimes}, arXiv:2409.13799.
\bibitem{G} B.~E.~Gunara, \emph{Horizon rigidity and future completeness in homogeneous Einstein spacetimes}, arXiv:2609.11979v2 (28 December 2026).
\bibitem{Ha} P.~Hartman, \emph{Ordinary differential equations}, 2nd ed., Classics in Applied Mathematics 38, SIAM, Philadelphia, 2002.
\bibitem{KL} \emph{Local and global $C^0$-inextendibility of inhomogeneous asymptotically Kasner-like and Fournodavlos--Luk spacetimes}, Hexagon preprint hexagon:2612.08052v1 (26 December 2026); no human author is claimed, submitting contributor T.~Tanaka.
\bibitem{Le1} P.~Le, \emph{Volume-distance-ratio asymptote and spacetime inextendibility}, arXiv:2507.23097v4.
\bibitem{Le2} P.~Le, \emph{Volume-distance-ratio asymptote and spacetime inextendibility for FLRW spacetimes}, arXiv:2508.03263v3.
\bibitem{Li} E.~Ling, \emph{The $C^0$-inextendibility of some spatially flat FLRW spacetimes}, arXiv:2404.08257v2.
\bibitem{OPP} M.~Ortaggio, V.~Pravda and A.~Pravdov\'a, \emph{Algebraic classification of higher dimensional spacetimes based on null alignment}, Class.\ Quantum Grav.\ 30 (2013), 013001; arXiv:1211.7289.
\bibitem{Pen} R.~Penrose, \emph{Singularities and time-asymmetry}, in: General Relativity: An Einstein Centenary Survey (S.~W.~Hawking and W.~Israel, eds.), Cambridge University Press, 1979, pp.~581--638.
\bibitem{P1} Sai Vemprala, \emph{Spacetime cannot be continued back through a power-law Big Bang: past $C^0$-inextendibility of decelerating power-law FLRW spacetimes}, Hexagon preprint hexagon:2612.12810v2 (December 2026).
\bibitem{P3} Sai Vemprala, \emph{Spacetime cannot be continued back through a focusing Kasner-like Big Bang}, Hexagon preprint hexagon:2612.13116 (December 2026).
\bibitem{S18} J.~Sbierski, \emph{The $C^0$-inextendibility of the Schwarzschild spacetime and the spacelike diameter in Lorentzian geometry}, J.\ Differential Geom.\ 108 (2018), no.~2, 319--378; arXiv:1507.00601.
\bibitem{S20} J.~Sbierski, \emph{On holonomy singularities in general relativity and the $C^{0,1}_{\mathrm{loc}}$-inextendibility of spacetimes}, Duke Math.\ J.\ 171 (2022), no.~14, 2881--2942; arXiv:2007.12049.
\bibitem{S23} J.~Sbierski, \emph{The $C^0$-inextendibility of a class of FLRW spacetimes}, arXiv:2312.07443v2.
\bibitem{SE} S.~M.~Scott and G.~Ericksson, \emph{Cosmological models with isotropic singularities}, in: Proceedings of the International Seminar on Mathematical Cosmology, Potsdam 1998 (M.~Rainer and H.-J.~Schmidt, eds.), World Scientific, Singapore, pp.~123--132; arXiv:gr-qc/9812022.
\bibitem{Sz} P.~Szekeres, \emph{A class of inhomogeneous cosmological models}, Comm.\ Math.\ Phys.\ 41 (1975), 55--64.
\bibitem{TM} \emph{Prove symmetry-free $C^0\cap W^{1,1}_{\mathrm{loc}}$ inextendibility of 4D particle-horizon contracting singularities}, pull request 1727 of the public GitHub repository \texttt{tomato414941/truth-mines} (merged 26 December 2026).
\bibitem{Tod03} K.~P.~Tod, \emph{Isotropic cosmological singularities: other matter models}, Class.\ Quantum Grav.\ 20 (2003), 521--534; arXiv:gr-qc/0209071.
\bibitem{Tod07} K.~P.~Tod, \emph{Isotropic cosmological singularities in spatially homogeneous models with a cosmological constant}, Class.\ Quantum Grav.\ 24 (2007), 2415--2432; arXiv:0704.2506.
\bibitem{Tod23} P.~Tod, \emph{Conformal methods in mathematical cosmology}, arXiv:2309.08367.
\end{thebibliography}
\end{document}